\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Zhengwang Luo},pdftitle={Uniform Torsion on Abelian Varieties in All Dimensions and Galois-Stable Cyclic Subgroups}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newenvironment{restated}[2]{%
  \par\medskip\noindent\textbf{#1~\ref{#2}.}\itshape
}{\par\medskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\Nm}{\mathrm N}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\trd}{trd}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\mass}{mass}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\Res}{Res}
\allowdisplaybreaks
\title[Uniform torsion on abelian varieties in all dimensions]{Uniform Torsion on Abelian Varieties in All Dimensions and Galois-Stable Cyclic Subgroups}
\author{Zhengwang Luo}
\address{Sichuan University, P.R. China}
\email{luozhengwang@stu.scu.edu.cn}
\date{December 2026}

\begin{document}
\begin{abstract}
Assuming weak Lang over finitely generated fields, a consequence of strong
Bombieri--Lang, we prove the generalized Merel conjecture in every dimension
$g\ge1$: rational torsion on abelian varieties is bounded in terms of
dimension and number field degree. For an abelian variety over a number
field $K$, the orders of finite $G_K$-stable cyclic subgroups are bounded
if and only if no $K$-simple isogeny factor has endomorphism algebra over
$K$ a CM field of degree twice its dimension.
The proof compares a variety and its cyclic quotient inside one polarized product.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Do the dimension of an abelian variety and the degree of its ground
field bound the number of rational torsion points? The uniform boundedness
conjecture asks for such a bound over all number fields at once.
Merel's theorem answers the question for elliptic curves. In higher
dimension one can ask first how large the order of a single point can be.
Its multiples form a cyclic subgroup. What changes if Galois preserves
the subgroup but can move its generator?

Assuming weak Lang over finitely generated fields, we prove uniform
boundedness of rational torsion for every $g\ge1$ (Theorem~\ref{thm:merel}).
Theorem~\ref{thm:cyclic} (Theorem D in the companion repository)
characterizes exactly when the orders of $G_K$-stable cyclic subgroups
are uniformly bounded in terms of dimension and field degree.

One cyclic subgroup supplies very little level structure. Even a precise
description of the endomorphism orders on the two sides of a cyclic
isogeny leaves a difficulty. The lattices $\Z_p^2$ and
$p^{-a}\Z_p\oplus\Z_p$ have the same maximal scalar order $\Z_p$,
yet their quotient is cyclic of order $p^a$ for arbitrary $a$.
One must control their relative position.

We apply integral order control once, to $A\times(A/C)$. In each
local matrix algebra the two coordinate spaces then share a single
embedded Morita multiplicity lattice $N_w$. A nonzero displacement
remaining after a bounded scalar shift would have an elementary
abelian quotient obtained by taking a simple right quotient before
tensoring with $N_w$. For a simple factor the dimension is
$n_Dd_0 f(w/p)$, where $f(w/p)$ is the residue degree at $w$
and the two algebra invariants are defined below.
When $n_Dd_0\ge2$, cyclicity therefore forces the displacement to vanish. The exceptional factors
admit stable cyclic subgroups of arbitrarily large order, while
reduction at two primes bounds their rational torsion.

\subsection{Background, notation, and the geometric input}

Merel's pioneering theorem \cite{Merel} settles dimension one. Cadoret and
Tamagawa's uniform open image results \cite{CT} give control in
families over a fixed curve for a fixed prime under their monodromy
hypotheses. Silverberg \cite{SilCM} and Gaudron and R\'emond \cite{GR} treat complex multiplication
(CM) in every dimension. For quaternionic multiplication (QM) the
local estimates of Clark and Xarles \cite{CX} apply to abelian surfaces.
Laga, Schembri, Shnidman and Voight \cite{LSSV} give sharper
information over $\Q$ for maximal quaternion orders.

Bakker and Tsimerman \cite{BT} proved geometric torsion bounds for
non-isotrivial families with real multiplication (RM) by the full
integer ring over complex curves, uniformly in the totally real
field. Abramovich and V\'arilly-Alvarado \cite[Theorem~1.5]{AVA}
studied high full prime-power level for principally polarized abelian varieties over a fixed number
field, semistable outside a fixed set, under conjectural hypotheses.
Looper and Yap \cite[Theorem~1.1]{LY} bound torsion over characteristic
zero curve function fields with zero trace in terms of dimension and
gonality. Gao and Gu \cite{GG} also treat function fields. Their
number-field estimate in Theorem~1.8 retains arithmetic parameters,
and Theorem~1.9 gives a conditional semistable result over a given
number field.

We use one arithmetic geometry input beyond the classical literature.
Weak Lang over finitely generated fields says that for every finitely
generated field $k$ of characteristic zero and every smooth projective
geometrically integral variety $W/k$ of general type with $\dim W>0$,
the set $W(k)$ is not Zariski dense. Strong Bombieri--Lang, as stated in the December 2026 preprint of OpenAI
\cite[Theorem~C(i)]{Vojta}, gives finiteness outside the proper closed
exceptional locus, with empty boundary. The field here can have positive
transcendence degree. It will contain coefficients of a dominant map
constructed over $\C$ in Section~\ref{sec:moduli}.

\begin{definition}
For a number field $K$ fix $\bar K\hookrightarrow\C$ and put
$G_K:=\operatorname{Gal}(\bar K/K)$. Stability means setwise stability
under this group. For an abelian variety $Y/K$ put
$T_Y:=H_1(Y(\C),\Z)$ and $V_Y:=T_Y\otimes\Q$. A subscript $p$
on a lattice denotes tensoring with $\Z_p$, on a rational space with
$\Q_p$. We use covariant Tate modules, via the compatible identifications
$T_Y/nT_Y\simeq Y[n](\bar K)$ sending $x$ to $x/n\bmod T_Y$.
A $K$-polarization is a polarization homomorphism defined over $K$.
Isomorphisms preserve the origin.
\end{definition}

\begin{definition}
For $K$-simple $Y$, let $\dagger$ be the Rosati involution of a
$K$-polarization. With composition as multiplication write
$\End^0_K(Y):=\End_K(Y)\otimes\Q$ and put
\[
 \begin{aligned}
  D_Y&:=\End^0_K(Y), & E_Y&:=Z(D_Y), & F_Y&:=E_Y^\dagger,\\
  d_Y&:=\sqrt{[D_Y:E_Y]}, & n_{D_Y}&:=\dim_{D_Y} V_Y .
 \end{aligned}
\]
Here $Z(D_Y)$ denotes the centre. Each nonzero endomorphism is an
isogeny, so $D_Y$ is a division algebra acting on the left. The
involution on the centre is independent of the polarization, since
changing it twists the adjoint by an inner automorphism. For one
factor we write $D,E,F,d_0,n_D$ for these invariants. For geometrically
simple $A$ put $D_{\rm geom}:=\End^0_{\bar K}(A)$ and
$n_{D_{\rm geom}}:=\dim_{D_{\rm geom}}V_A$.
\end{definition}

In particular $2\dim Y=n_{D_Y}d_Y^2[E_Y:\Q]$. The field of definition
in this formula matters even for an elliptic curve.

\begin{definition}
For $X/K$ of dimension $s$ put $\OO:=\End_K(X)$,
$\mathcal D:=\OO\otimes\Q$, $Z(X):=X^4\times(X^\vee)^4$ and
$L_Z:=T_{Z(X)}$. For $M\ge1$ put $\LL(M):=\lcm(1,\ldots,M)$.
A projective variety is \emph{GeM} if every positive-dimensional
integral subvariety after extension to an algebraically closed field
is of general type, tested on a smooth projective model.
\end{definition}

For a prime $N>12h$ fix a primitive $N$th root $\zeta_N$ and put
$k_N:=\Q(\zeta_N)$. Write $X_h(N)$ for the fine moduli space over
$k_N$ of principally polarized abelian varieties of dimension $h$
with full symplectic level $N$ relative to $\zeta_N$. The pairing on
the standard module is read using $\zeta_N^a\mapsto a$.

\paragraph{Related work.}
This manuscript and the companion repository
\href{https://github.com/OurGoldbachProofs/abelian-surface-uniform-torsion}{\nolinkurl{OurGoldbachProofs/abelian-surface-uniform-torsion}}
first appeared on 13 December 2026. The proof was developed independently
of Alp\"oge's \href{https://alpo.ge/statements_only.tar.gz}{statement archive}
of 7 December 2026, which contained no human-readable proof, and of the
Hexagon preprint \href{https://hexagonmath.org/2612.01616v1}{2612.01616},
which proceeds via generalized Szpiro.

\subsection{Main results and proof architecture}

The first bound counts points separately in each field. All our
bounds are existential.

\begin{restated}{Theorem}{thm:moduli}
For $h,D\ge1$ and a prime $N>12h$ there is a positive integer
$U(h,N,D)$ such that $\#X_h(N)(L)\le U(h,N,D)$ for every number
field $L\supset k_N$ of degree at most $D$ over $\Q$.
\end{restated}

On $Z(X)$ the level stays fixed as the homology lattice varies
through a polarized genus. Counting its classes bounds the mass
of every simple block. The discriminants in this mass then give
the following finiteness theorem, denoted M1.

\begin{restated}{Theorem}{thm:m1}
For fixed $s,d\ge1$, the algebras $\End^0_K(X)$ of $s$-dimensional
abelian varieties over number fields of degree at most $d$ represent
only finitely many $\Q$-isomorphism classes.
\end{restated}

In the same range the compact subgroup fixing the original lattice has
bounded index in a product of maximal compact subgroups. We use this
index to recover integral endomorphisms (M2).

\begin{restated}{Theorem}{thm:m2}
For $s,d\ge1$ there is a positive integer $b(s,d)$ such that for
every $s$-dimensional $X/K$ with $[K:\Q]\le d$ and every maximal order $\RR$ containing $\OO$ in
$\mathcal D$ one has
\[
 [\RR:\OO]\mid b(s,d),\qquad b(s,d)\RR\subset\OO\subset\RR .
\]
For every prime $p$ there is a maximal order $\mathcal M_p$ in
$\End^0_K(Z(X))\otimes\Q_p$ with $b(s,d)\mathcal M_p L_{Z,p}\subset L_{Z,p}$.
\end{restated}

For the polarization result (M3), a marking identifies the rational
endomorphism algebra of a maximal-order model $X_*$ and its integral
order with a fixed algebra and maximal order $\RR$ carrying a specified
positive involution $\sigma$ on the algebra. Denote the fixed centres
of its simple blocks by $F_i$. For a polarization $\lambda_0$ put
$T:=T_{X_*}$ and $S:=\{x\in V_{X_*}:E_{\lambda_0}(x,T)\subset\Z\}$,
where $E_{\lambda_0}$ is the alternating Riemann form. Write
$\mathfrak i:=\prod_i\mathfrak i_i$ for a tuple of fractional ideals
acting blockwise and $M:=M(s,d)$ for the comparison integer.

\begin{restated}{Theorem}{thm:m3}
For fixed $s,d$ there are a finite list of marked pairs
$(\RR,\sigma)$ and integers $M(s,d)\ge1$ and $P(s,d)\ge1$.
Every $s$-dimensional $X/K$ with $[K:\Q]\le d$ admits a $K$-isogeny of degree at most
$b(s,d)^{2s}$ to a maximal-order model $X_*$ with a listed
marking and a $K$-polarization inducing $\sigma$. For every
$s$-dimensional $X_*/K$ with $[K:\Q]\le d$ and such a marking and every integral $K$-polarization $\lambda_0$ inducing
$\sigma$, there exist fractional ideals $\mathfrak i_i(T,\lambda_0)$
of $F_i$ such that
\[
                  M\mathfrak i T\subset S\subset M^{-1}\mathfrak i T .
\]
Both $X_*$ and $X$ admit $K$-polarizations of degree at most $P(s,d)$.
\end{restated}

The ideals can vary with the polarization. M3 is independent of the
proofs of the next three results. In the cyclic criterion we use
$M(g,d)$ locally for the common multiple of subgroup orders.

\begin{restated}{Theorem}{thm:cyclic}
For each $g,d\ge1$ there is a positive integer $M(g,d)$ such that
for every $g$-dimensional $A/K$ with $[K:\Q]\le d$ the following
conditions are equivalent.
\begin{enumerate}
\item The orders of finite $G_K$-stable cyclic subgroups of $A(\bar K)$ are bounded.
\item Every such order divides $M(g,d)$.
\item No $K$-simple isogeny factor $Y$ of $A$ has $\End^0_K(Y)$
a CM field of degree $2\dim Y$.
\end{enumerate}
For $K$-simple $A$ with $n_{D_A}d_A\ge2$, every such order divides
$b(2g,d)^2$. If the third condition fails, a single prime $p$
occurs to every positive power as such an order on $A$ itself.
\end{restated}

For $E_0:y^2=x^3-x$ over $\Q$ the algebra is $\Q$ and
$n_Dd_0=2\cdot1=2$. Over $\Q(i)$ the algebra becomes $\Q(i)$,
so $n_Dd_0=1$. Since $(2+i)(2-i)=5$, the kernels of $(2+i)^a$
are cyclic of order $5^a$ for every $a\ge1$
(Example~\ref{ex:gauss}).

\begin{restated}{Theorem}{thm:merel}
For every $g,d\ge1$ there is an integer $B(g,d)$ such that
$\#A(K)_{\tors}\le B(g,d)$ for every abelian variety $A/K$ of
dimension $g$ over a number field of degree at most $d$.
\end{restated}

In dimension one the degrees of the two successive level extensions
are bounded by $(9-1)(9-3)=48$ and $(25-1)(25-5)=480$.
Thus with $d'_1:=48d$ and the two-place bound $W_1(d)$ of
\eqref{eq:weil}, we obtain $B(1,d):=\max\{W_1(d),b(2,d'_1)^4\}$
directly. There is no lower-dimensional term.

For a second construction fix distinct primes $N_1,N_2>768g$ and put
$m_j:=|\GL_j(\F_3)|$ for $j\ge1$. Define
\[
 M_0(g,d):=m_{128g}\max_{i=1,2}
 U\bigl(64g,N_i,d(N_i-1)|\GL_{2g}(\F_{N_i})|\bigr).
\]
The direct integral Zarhin slice uses the initial lattice itself.

\begin{restated}{Theorem}{thm:u3}
Let $A/K$ be geometrically simple of dimension $g$ with
$[K:\Q]\le d$ and $n_{D_{\rm geom}}\ge3$. Every finite $G_K$-stable
cyclic subgroup $C\subset A(\bar K)$ satisfies
$\#C\mid\LL(M_0(g,d))$.
\end{restated}

Figure~\ref{fig:proof} separates the two uses of full level. The
upper path controls the relative position of two lattices. The direct
slice counts quotients of a fixed power.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,align=center,
 result/.style={inner sep=4pt,fill=black!6,rounded corners=2pt},
 flow/.style={-{Stealth[length=4.5pt]},semithick}]
\node[result] (mod) at (0,0) {Thm.~\ref{thm:moduli}\\Full level};
\node[result] (alg) at (3,0) {Thm.~\ref{thm:m1}\\Algebras};
\node[result] (ord) at (6,0) {Thm.~\ref{thm:m2}\\Orders};
\node (lat) at (9,0) {Common $N_w$};
\node[result] (cyc) at (12,0) {Thm.~\ref{thm:cyclic}\\Cyclic orders};
\node[result] (pol) at (4.5,-1.65) {Thm.~\ref{thm:m3}\\Polarizations};
\node[result] (slice) at (0,-1.65) {Thm.~\ref{thm:u3}\\Direct slice};
\node[result] (tor) at (9,-1.65) {Thm.~\ref{thm:merel}\\Torsion};
\node (cm) at (12,-1.65) {Maximal CM\\Weil bound};
\node (ind) at (9,-2.85) {Strong induction};
\foreach \a/\b in {mod/alg,alg/ord,ord/lat,lat/cyc,lat/tor,alg/pol,ord/pol,mod/slice,cm/tor,ind/tor}
 \draw[flow] (\a) -- (\b);
\end{tikzpicture}
\caption{The two lattice constructions and their arithmetic consequences.}
\label{fig:proof}
\end{figure}

The accompanying Lean 4 development
checks numerical identities, the cyclic subquotient argument and the
induction for abstract families under explicit hypotheses.
The recorded build of \texttt{VerifyAll.lean} reports only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}
among dependencies of the forty inspected core declarations, with no
\texttt{sorryAx}. Six completed community reduction modules and typed
bridge glue are integrated under \texttt{lean/AllGMerel/Community/}
(statically audited for trust-base hygiene and exact signature match;
a fresh combined build replay of \texttt{VerifyCommunityGlue.lean}
remains pending). Section~\ref{sec:examples} identifies the six
arithmetic hypotheses, their community reductions, and the remaining
family and slice assumptions in \texttt{lean/AllGMerel/}.

\section{Uniform full-level moduli finiteness on Baily--Borel compactifications}
\label{sec:moduli}

\subsection{Products and uniformity in a projective family}

Fix $h$ and $N$ as in the introduction. The moduli and compactification
theorems \cite{FC,BB} give a smooth moduli space with normal projective
minimal compactification $Y:=X_h(N)^*$. Over $\C$, fixing the pairing
selects the quotient of Siegel space by the principal congruence
subgroup of level $N$. Indeed symplectic bases modulo $N$ lift
integrally by Lemma~\ref{lem:lift} below, and level $N$ kills the
finite stabilizers by the congruence argument in Section~\ref{sec:genus}.
Thus the open space is connected and smooth, hence geometrically
integral, as is its closure.

Brunebarbe \cite[Corollary~1.6]{Br} proves that $Y$ is GeM for
$N>12h$. The statement includes positive-dimensional subvarieties
in the boundary. We count on $Y$ itself throughout. A resolution could
introduce rational curves even over a smooth point. To check the GeM
property one can work over $\C$, since a subvariety and a smooth
projective model are defined over a finitely generated field and
pluricanonical sections commute with field extension.

\begin{lemma}\label{lem:product}
Every power $Y^e$, $e\ge1$, is GeM.
\end{lemma}
\begin{proof}
Induct on $e$ over $\C$. Let $Z\subset Y^e$ be integral of positive
dimension and let $B$ be its image in $Y^{e-1}$. If $B$ is a point
use the last factor. If $\dim B=\dim Z$, the generically finite
projection gives the result by ramification on smooth projective
models. The pullback of the big canonical divisor of the base is big,
and the ramification divisor is effective.

Suppose $0<\dim B<\dim Z$. Let $L$ be the relative algebraic closure
of $\C(B)$ in $\C(Z)$. It is finite over $\C(B)$. Take a smooth
projective model $B'$ of $L$ and resolve the induced rational map
to obtain a surjective morphism $Z'\to B'$ of smooth projective
models \cite{Har,Hir}. The finite part of its Stein factorization
is birational since $\C(Z)/L$ is regular. Normality of $B'$ makes
this finite map an isomorphism. The fibres are connected and the
general fibre is smooth, hence geometrically integral.

To identify this fibre, shrink $B$ so that the intermediate
normalization is finite \'etale. Its sheets at a geometric generic
point label the components of the original generic fibre. Each
component is a subvariety of the last copy of $Y$. The open sets
giving the birational identifications meet every component densely,
since the complements have smaller generic fibre dimension and the
conjugate components have equal dimension. By generic flatness and
the fibre dimension theorem this remains true over a dense open.
Thus a general fibre of $Z'\to B'$ is birational to a positive-dimensional
subvariety of $Y$. Both this fibre and $B'$ are of general type,
the latter by the generically finite case. Viehweg's addition
theorem \cite{Vie} now gives
$\kappa(Z')\ge\dim B'+(\dim Z'-\dim B')=\dim Z$.
\end{proof}

The next argument converts non-density into a bound in a family.
The base need not be proper. We carry out the component choices
over $\C$ and keep track of the field needed at the last step.

\begin{lemma}\label{lem:family}
Let $\mathcal X\to B$ be a projective family over a number field $k$
with base of finite type and GeM geometric fibres. The numbers
$\#\mathcal X_b(k)$ for $b\in B(k)$ are bounded.
\end{lemma}
\begin{proof}
We give the fibre-power reduction of \cite[Theorems 1.5 and 1.7]{AV},
including the stabilization and component choices. Assume the numbers
are unbounded. In the $n$-fold fibre power, with zeroth power $B$,
let $F_n(m)$ be the reduced closure over $\C$ of the ordered tuples of $n$
distinct $k$-points in one rational fibre extendible to $m$ distinct
$k$-points there, $m\ge n$. These decreasing closed sets stabilize
to nonempty $F_n$ at some index $m_n$. On each irreducible component
the defining tuples for any fixed $m\ge m_n$ are dense, as is seen
by deleting the other components. Any coordinate deletion maps
$F_{n+1}$ onto $F_n$. Indeed use the same sufficiently large $m$
at both levels and use projectivity to close the image.

For a component $G$ of $F_n$ let $i(G)$ be the largest dimension of
a component of the generic fibre of $F_{n+1}$ over $G$. If it is
zero, on a nonempty open of $G$ away from the other components the
number of geometric points in a fibre is bounded by some $c$
(by generic finiteness and properness). In the argument of
\cite[Lemma~2.6]{AV} take precisely
\[
                 m:=\max\{m_n,m_{n+1},n+c+1\}.
\]
An extendible tuple on this open has at least $m-n>c$ possible next
coordinates, all in the stabilized $F_{n+1}$. This is impossible.

Choose $n,G$ realizing the least of all $i(G)$, say $i\ge1$.
For each $a\ge1$ choose successively a component dominating the
previous one with maximal generic relative dimension. Such a component
is a component of the whole next power $F_{j+1}$, since any larger
irreducible set would still map into the same maximal component of
$F_j$. We arrive at a component $H\subset F_{n+a}$ of relative
dimension at least $ai$ over $G$. Write $\eta$ for the generic point
of $G$ and $P_\eta:=(F_{n+1})_\eta$. Every new coordinate can follow
the initial $n$ coordinates by deletion of the others. Consequently
\[
 H_\eta\subset P_\eta^a,\qquad
 ai\le\dim H_\eta\le a\dim P_\eta=ai .
\]
All geometric components of the integral generic fibre $H_\eta$
are conjugate, hence of dimension $ai$. Each is a whole product
of $a$ top-dimensional geometric components of $P_\eta$, by equality
of dimensions. If there are $c'$ possible factors, one occurs at
least $\lceil a/c'\rceil$ times.

We explain why these repetitions give a dominant map from $H$ itself.
For each top-dimensional component over $\C(G)$ let $D$ be its
closure over $G$ and $L_D$ the relative algebraic closure of $\C(G)$
in $\C(D)$. Normalize a dense normal open of $G$ in $L_D$, obtaining
$\widetilde G_D$. The regular extension $\C(D)/L_D$ gives a
geometrically integral generic fibre of $D\dashrightarrow\widetilde G_D$.
Thus the embeddings of $L_D$ into $\overline{\C(G)}$ label the
geometric factors above $D$, as in \cite[Lemma~2.3]{AV}.

Choose one geometric component of $H_\eta$ and $b\ge\lceil a/c'\rceil$
positions having the same $D$ and the same label. Each projection
dominates $D$. The resulting embeddings
$L_D\hookrightarrow\C(H)$ agree in the function field of the chosen
geometric component, because they induce the same label. The map
from $\C(H)$ into that field is injective, so the embeddings already
agree in $\C(H)$. Hence projection to these positions factors
rationally through the main component of the $b$-fold fibre power
over $\widetilde G_D$. Its generic fibre is geometrically integral.
After extension by the chosen label the image contains a dense open
of the full product. This proves dominance.

Take a smooth projective model of the generic fibre over $L_D$
and spread it out over a smooth irreducible open of $\widetilde G_D$,
together with both maps on the birational opens. Shrink so that
the family is smooth projective with geometrically integral fibres
and the opens are dense in each fibre. Indeed, over the finite
\'etale locus the chosen sheet after base change is open and closed
by the diagonal. On this sheet the new coordinate embeds the original
generic component in a fibre of $\mathcal X$. The fibre dimension
argument of Lemma~\ref{lem:product} shows that general fibres of the
new family are birational to subvarieties of these fibres of
$\mathcal X$, of dimension $i>0$. They are of general type.

By Abramovich \cite[Theorem~0.1]{Abr} some fibre power of this family
dominates a positive-dimensional variety of general type. There are
only finitely many $D$ before $a$ is chosen. Take $a$ at least $c'$
times the largest required power and forget surplus coordinates.
The birational identifications and the preceding dominance give a
dominant rational map $\psi:H\dashrightarrow W$ to a smooth projective
model of such a target.

Choose an affine chart of the original base meeting the generic
image of $H$ and a dense open $H^\circ$ of definition of $\psi$
above it. Let $K_0\subset\C$ be generated over $k$ by the finitely
many coefficients of equations and gluing data for $H$ in the fibre
power, a projective embedding of $W$, $H^\circ$ and
$\psi|_{H^\circ}$. Use subscript zero for the descended objects.
Geometric integrality, smoothness of $W_0$ and dominance can be
tested after extension to $\C$. Base change of pluricanonical
sections gives general type for $W_0$. Each original $k$-tuple on
$H^\circ$ belongs to $H_0^\circ(K_0)$, since equations and open
conditions can be checked over $\C$. These tuples are dense, so
their images are dense in $W$ and lie in $W_0(K_0)$. This contradicts
weak Lang over $K_0$ by \cite[Theorem~C(i)]{Vojta}.
\end{proof}

\subsection{Varying the field by restriction of scalars}

The preceding lemma counts over a fixed field. To let the field
vary, we put the multiplication table of a finite \'etale algebra
in the base of the family. A primitive element gives particularly
simple parameters. For each positive integer $e$ put
\[
 \begin{aligned}
  f(x)&:=x^e+a_1x^{e-1}+\cdots+a_e,\\
  B_e&:=\operatorname{Spec} k_N[a_1,\ldots,a_e,1/\disc(f)],\qquad
  T_e:=\operatorname{Spec}_{B_e}\bigl(\OO_{B_e}[x]/(f)\bigr).
 \end{aligned}
\]
Then $T_e\to B_e$ is finite \'etale of degree $e$. We seek a family
whose points on a $B_e$-scheme $R$ are the $k_N$-morphisms
$R\times_{B_e}T_e\to Y$.

\begin{proposition}\label{prop:descent}
This functor is represented by a projective $B_e$-scheme
$\mathcal X_e$ with geometric fibres isomorphic to $Y^e$ after
base change to the corresponding algebraically closed fields.
\end{proposition}
\begin{proof}
Over the finite \'etale $S_e$-torsor ordering the roots of $f$,
the root scheme becomes a disjoint union of $e$ sections. Thus
the desired family there is the constant product $Y^e$ with
permutation descent datum. To descend a projective embedding,
choose $Y\hookrightarrow\mathbb P(V)$ over $k_N$. The product
followed by the Segre map
\[
 Y^e\hookrightarrow\mathbb P(V)^e\hookrightarrow
 \mathbb P(V^{\otimes e})
\]
is equivariant for the linear action permuting tensor factors.
Faithfully flat descent gives a vector bundle $\mathcal E$ on
$B_e$ from the trivial bundle with this action. The invariant ideal
sheaf descends on the projective bundle, giving a closed immersion
$\mathcal X_e\hookrightarrow\mathbb P(\mathcal E)$ globally over
$B_e$. The identification of functors descends as well, since the
two identifications on the double overlap differ by precisely the
permutation of sections \cite{BLR}. The torsor splits over every
geometric point, giving the assertion on fibres.
\end{proof}

\begin{theorem}\label{thm:moduli}
For $h,D\ge1$ and a prime $N>12h$ there is a positive integer
$U(h,N,D)$ such that $\#X_h(N)(L)\le U(h,N,D)$ for every number
field $L\supset k_N$ of degree at most $D$ over $\Q$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:product} the fibres in Proposition~\ref{prop:descent}
are GeM. Apply Lemma~\ref{lem:family} over $k_N$ for each
$1\le e\le\lfloor D/[k_N:\Q]\rfloor$. A primitive element for
$L/k_N$ of degree $e$ supplies a point $b\in B_e(k_N)$ with
$(T_e)_b\simeq\operatorname{Spec}L$. In particular
\[
 \#X_h(N)(L)\le\#Y(L)=\#(\mathcal X_e)_b(k_N).
\]
Taking the maximum of the finitely many bounds and one proves the
theorem, including an empty range of fields.
\end{proof}

When a collection of principally polarized varieties has all $N$-torsion rational over one
such $L$, each admits a symplectic basis over $L$. Identify the
perfect Weil pairing with an alternating form via $\zeta_N^a\mapsto a$,
rescale a companion vector by $u^{-1}$ for a pairing $\zeta_N^u$,
and split off successive hyperbolic planes. Geometrically distinct
polarized classes yield distinct points. No compatibility of these
bases with intervening isogenies is needed.

\section{The adelic Zarhin genus and block separation}\label{sec:genus}

\subsection{A principal polarization and its rational isometries}

We recall the lattice conventions from \cite{Mum,BL}. Fix a complex
embedding, put $T:=H_1(A(\C),\Z)$, and use the sign $E(x,Jx)>0$ for $x\ne0$,
where $E$ is the Riemann form of a polarization $\lambda$ and $J$
is the complex structure. Write $T^\#:=\{x\in T_\Q:E(x,T)\subset\Z\}$,
where $T_\Q:=T\otimes\Q$. For $H\subset T^\#/T=\ker\lambda$ let
$T'/T=H$. The kernel pairing is $\exp(2\pi i E)$ on lifts, up to
inversion. Thus isotropy is equivalent to integrality on $T'$.
Suppose $H$ is isotropic. Positivity and complex invariance persist, so the quotient $q$ has
a unique polarization $\nu$ pulling back to $\lambda$, with
\begin{equation}\label{eq:descent}
 \nu=(q^\vee)^{-1}\lambda q^{-1},\qquad
 \deg\nu=\deg\lambda/|H|^2 .
\end{equation}
Inverses here are rational homomorphisms. Integrality can be tested
on complex lattices, or by clearing a denominator and testing
factorization through multiplication by it. If $H$ is stable the
quotient descends, and uniqueness descends the homomorphism. No
specified theta divisor has to descend.

We will use the following form of Minkowski's congruence argument.

\begin{lemma}\label{lem:mink}
For any odd prime $p$ the group $1+pM_s(\Z_p)$ is torsion free.
The integral isometry group of a positive definite real form on a
lattice of rank at most $s$ has order at most $m_s$.
\end{lemma}
\begin{proof}
A positive definite real form on a lattice
of rank $s$ has finite integral isometry group by compactness and
discreteness. Any finite integral matrix group injects modulo three.
Indeed for an odd prime $p$ a nontrivial torsion element in
$1+pM_s(\Z_p)$ would yield an element $1+p^jD$ of prime order
$\ell$, $j\ge1$, $D\not\equiv0\bmod p$. For $\ell\ne p$ reduce its
$\ell$-th power modulo $p^{j+1}$. For $\ell=p$ reduce modulo
$p^{j+2}$. In either case the linear term survives alone.
This proves the Minkowski congruence assertion also for $p=5$.
It bounds the isometry group by $m_s$ in any integral basis, even
for a nonintegral form. Polarized automorphisms in dimension $h$
preserve the metric $E(x,Jy)$, so their number is at most $m_{2h}$.
\end{proof}

Choose a $K$-polarization $\lambda$ on $X$, for instance from a
projective embedding. Put $T:=T_X$, $m:=\exp\ker\lambda$,
$Z:=Z(X)$ and $h:=8s$. In rational homology use $\lambda^{-1}$ on
the dual coordinates, so $L_Z=T^4\oplus(T^\#)^4$. The four-square
theorem \cite{HW} gives an integral quaternion of norm $m-1$.
Its left multiplication matrix $B$ satisfies $B^tB=BB^t=(m-1)I_4$,
also for the zero quaternion when $m=1$. In Zarhin's construction
\cite{Zar} take
\[
 Q:=\begin{pmatrix}I_4&B\\B^t&mI_4\end{pmatrix},
 \qquad
 U:=\begin{pmatrix}I_4&-B\\0&I_4\end{pmatrix}.
\]
Then $U^tQU=I_8$ and $\det U=1$.
The Riemann form $E_\lambda\otimes Q$ on $L_Z$ gives a principal
polarization $\lambda_Z$. Indeed in the original coordinates
its matrix and inverse are
\[
 \begin{pmatrix}
 \lambda I_4&B\\ B^t&m\lambda^{-1}I_4
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 m\lambda^{-1}I_4&-B\\-B^t&\lambda I_4
 \end{pmatrix}.
\]
Both are integral because $[m]$ factors through $\lambda$.
The two products are the identity by the norm equation, and the
congruence by $U$ gives positivity. This congruence diagonalizes
the rational coefficient form. The dual summands of $L_Z$ remain
essential in integral computations.

Poincar\'e complete reducibility over $K$ gives
\[
 \begin{aligned}
 X&\sim_K\prod_i X_i^{m_i},\\
 \mathcal D&=\prod_i M_{m_i}(D_i),\\
 \End^0_K(Z)&=\prod_i M_{8m_i}(D_i),
 \end{aligned}
\]
where the $X_i$ are pairwise nonisogenous $K$-simple varieties
and $D_i:=\End^0_K(X_i)$. A positive involution fixes every
primitive central idempotent. Otherwise a nonzero idempotent
would have zero product with its adjoint, contradicting positivity.
Use $E_i:=Z(D_i)$, $F_i:=E_i^\dagger$ and $d_i^2:=[D_i:E_i]$.
The decomposition follows since distinct simple classes have zero
cross-homomorphisms and a polarization identifies each with its
dual up to $K$-isogeny. Relative to a polarization of $X_i$, the
polarization on its multiplicity space is given by an invertible
self-adjoint matrix. On $Z$ its form occurs eight times orthogonally.

Let $\mathcal G$ be the isometry group of $\lambda_Z$ inside
$\End^0_K(Z)^\times$ and $G:=\mathcal G^\circ$. Thus
$G=\prod_i\Res_{F_i/\Q} G_i$ for the connected block isometry
groups $G_i$. By the classification of positive involutions
\cite{Mum,KMRT}, their absolute groups in Albert types I to IV are,
respectively, $\mathrm{SO}_{a},\mathrm{SO}_{2a},\Sp_{2a},\GL_{ad_i}$
with $a:=8m_i$. All real groups are compact by positivity.
In Types II and III the centre is totally real and the coefficient
algebra is quaternionic. Relative to canonical conjugation the
forms on right modules are skew-hermitian in II and hermitian in III.
Indeed an orthogonal quaternion involution is conjugation followed by
$\operatorname{Int}(c)$ with $\bar c=-c$. Left multiplication of
the values of its hermitian form by $c^{-1}$ changes the sign of
the symmetry. Type IV has CM centre $E_i$ quadratic over $F_i$.

\begin{lemma}\label{lem:hyper}
The orthogonal blocks have trivial discriminant over $F_i$.
At every finite place of $F_i$ the eightfold coefficient form is
hyperbolic.
\end{lemma}
\begin{proof}
In the diagonal eightfold model take four skew blocks
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
on pairs of copies. Their direct sum is invertible and has reduced
norm one, as is seen after splitting. The discriminant formula
\cite[\S\S 2, 7]{KMRT} multiplies this norm by $(-1)^{ad_i/2}=1$.
The skew element itself is rational over $F_i$, so the computation
determines the square class over that field.

At a finite completion $F_v$, choose $q\in(-1,-1)_{F_v}$ of
reduced norm $-1$. In the split case use the determinant, and in
the division case use local reduced norm surjectivity \cite{Reiner}.
At $2$ one can already start over $\Q_2$ with
$2^2+1^2+1^2+1^2=7\equiv-1\bmod8$ and lift in an odd variable by
Hensel's lemma, since the error valuation exceeds twice the derivative
valuation. Left multiplication gives $C^tC=-I_4$. The graphs of
$C$ and $-C$ are totally isotropic in $(F_v^8,I_8)$ and complementary
since $2C$ is invertible. Tensor both with the coefficient module.
They are still complementary and perfectly paired. This proves the
assertion also over a quaternion division algebra.
\end{proof}

\subsection{Realizing the genus and separating its factors}

Write $\mathbb A_f$ for the finite adeles of $\Q$ and put
$\widehat L_Z:=L_Z\otimes\widehat\Z$. Denote its stabilizers in
$\mathcal G(\mathbb A_f)$ and $G(\mathbb A_f)$ by $\widetilde K$
and $K_L$, respectively. The second is compact open and factors
over rational primes. It can couple several blocks above the same
prime, just as the lattice $\Z_p(1,1)+p\Z_p^2$ ties two residues
together.

For a group $G$ compact at infinity and a compact open subgroup $J$ write
\[
 h(G,J):=\#\bigl(G(\Q)\backslash G(\mathbb A_f)/J\bigr),\qquad
 \mass(G,J):=\sum_{[u]\in G(\Q)\backslash G(\mathbb A_f)/J}
             |G(\Q)\cap uJu^{-1}|^{-1}.
\]
Use the same conventions over each $F_i$. The stabilizers are finite
by adelic discreteness and compactness at infinity. Fix a prime
$N>12h$ depending only on $s$ and put
\[
 D_N:=d(N-1)|\GL_{2s}(\F_N)|,\qquad C(s,d):=2^s U(h,N,D_N).
\]

\begin{proposition}\label{prop:genus}
One has $h(G,K_L)\le C(s,d)$.
\end{proposition}
\begin{proof}
For $u\in\mathcal G(\mathbb A_f)$ put $L_u:=V_Z\cap u\widehat L_Z$.
Lattice patching gives $\widehat L_u=u\widehat L_Z$ by the Chinese
remainder theorem between common scalar bounds. Every $u_p$ commutes
with $G_K$ on rational Tate modules as it belongs to the local
$K$-endomorphism algebra. Thus for any positive integer $a$ with
$aL_Z\subset L_u$, the finite group $a^{-1}L_u/L_Z$ defines a
subgroup over $K$. Let $q_u:Z\to Z_u$ be its quotient and put
$\alpha_u:=a q_u^{-1}$ in rational homomorphisms. Then
$\alpha_u T_{Z_u,p}=u_p L_{Z,p}$ at every prime.

The form $\lambda_u:=\alpha_u^\vee\lambda_Z\alpha_u$ is positive
and locally self-dual at every finite prime. It therefore defines
an integral principal polarization. Its pullback is $a^2\lambda_Z$,
and uniqueness in rational homomorphisms gives descent. Under these
identifications a polarized $K$-isomorphism is precisely a rational
isometry carrying one lattice onto the other. Indeed integrality
of a rational homomorphism $f/m$ means that $f$ kills the source
$m$-torsion, so $f$ factors through multiplication by $m$ over $K$.
The full double classes thus classify the resulting polarized
$K$-varieties.

The field $M:=K(X[N],\mu_N)$ has degree at most $D_N$ and contains
the full level of $Z$ by Cartier duality. Fix a symplectic basis
$\beta$ of $Z[N]$ there. The integral symplectic isomorphism
$\alpha_u^{-1}u_N$ of Tate lattices reduces to a $G_K$-equivariant
isomorphism $j_u:Z[N]\to Z_u[N]$, even when $N\mid a$.
Give the target the marking $j_u\beta$. Equal moduli points supply
a geometric polarized isomorphism inducing $j_{u'}j_u^{-1}$.
All its $K$-conjugates induce the same map on level. Their ratios
are polarized automorphisms trivial modulo $N$, hence trivial by
Lemma~\ref{lem:mink}. Thus the isomorphism descends to $K$. Choosing
one representative per full class now bounds their number by
$U(h,N,D_N)$, by Theorem~\ref{thm:moduli}.

In any fibre of the connected-to-full class map fix a connected
representative $u$. Write two others as $u_j=\gamma_j u k_j$
with $\gamma_j\in\mathcal G(\Q)$ and $k_j\in\widetilde K$.
On every orthogonal block the reduced norm sign of $k_j$ at
every finite place is forced by the inverse rational sign of
$\gamma_j$. Equal rational sign tuples give
$\gamma_2\gamma_1^{-1}\in G(\Q)$ and $k_1^{-1}k_2\in K_L$.
Thus each fibre has at most $2^s$ classes.
\end{proof}

For each block and finite place choose a maximal compact $H_{iv}$
containing the projection of $K_L$. Put $H_i:=\prod_v H_{iv}$
and $H:=\prod_i H_i$. These form a coherent family. Indeed spread
out the faithful closed representation of $G$ on $V_Z$ using $L_Z$.
Outside a finite set its closure is reductive, the central idempotents
and restrictions of scalars extend integrally, and its integral
points are precisely the lattice stabilizer. These hyperspecial
groups are already maximal compact. At this point the finite set
can depend on $X$.

\begin{proposition}\label{prop:separation}
For every block $i$ one has
\[
 m_{2h}^{-1}\le\mass(G_i,H_i)\le C(s,d),\qquad
 [H:K_L]\le m_{2h}C(s,d).
\]
\end{proposition}
\begin{proof}
The map on class sets induced by inclusion is onto. The product
decomposition at the larger level gives
\[
 1\le h(G_i,H_i)\le\prod_j h(G_j,H_j)=h(G,H)
       \le h(G,K_L)\le C(s,d).
\]
Mass is at most the number of classes. Above $[u]$ at level $H$
the classes are the orbits of $\Gamma_u:=G(\Q)\cap uHu^{-1}$
on $H/K_L$. Summing reciprocal stabilizer sizes gives
$[H:K_L]/|\Gamma_u|$. In particular
\[
 \mass(G,K_L)=[H:K_L]\prod_i\mass(G_i,H_i).
\]
The group $\Gamma_1$ preserves a rank-$2h$ lattice, for example the
sum of its translates of $L_Z$. Lemma~\ref{lem:mink} bounds its order
by $m_{2h}$. Each block identity stabilizer embeds in $\Gamma_1$,
giving the lower bound from its identity term. The identity fibre
has at least $[H:K_L]/m_{2h}$ classes, giving the index bound.
\end{proof}

\section{Prasad mass computations and algebra finiteness}\label{sec:mass}

\subsection{Normalization and local reductive quotients}

Work over the totally real field $F$ of one block, writing $G,H$
for $G_i,H_i$, $a:=8m_i$, $e:=[F:\Q]$ and $D_F,D_E$ for absolute
discriminants. Let $\pi:S\to G$ be the simply connected cover of the
derived group followed by inclusion. The ranks below ensure that $S$
is absolutely almost simple. We first specify the compact groups to
which the simply connected formula applies.

Write $P_f$ for the pointwise fixer of $f$ in $S(F_v)$.
\begin{lemma}\label{lem:facet}
For a point $x$ fixed by $H_v$ in the reduced building and the open
facet $f$ containing it,
\[
 P_f=\operatorname{Stab}_{S(F_v)}(x)
      =\operatorname{Fix}_{S(F_v)}(f)=\pi^{-1}(H_v)
\]
is a parahoric, including when $f$ has positive dimension.
\end{lemma}
\begin{proof}
A compact group fixes a point by the building fixed point theorem.
The simply connected group preserves types, so a stabilizer of an
interior point fixes the facet pointwise and is the connected
parahoric \cite[\S\S 2--3]{Tits}. The group $H_v$ can permute
vertices of $f$, but its conjugation lifts to $S$ and normalizes
$P_f$. Thus $H_v\pi(P_f)$ is compact, hence equals $H_v$. The reverse
inclusion follows since every element above $H_v$ fixes $x$.
\end{proof}

With compact centre the setwise facet stabilizer fixes its barycentre
and is compact, hence equals $H_v$. Moving an incident chamber into
a fixed chamber gives finitely many conjugacy classes. For a split
unitary centre the group is $\GL_j(\Delta)$ over a division algebra.
A compact subgroup preserves the sum of its translates of a full
right lattice, a finite sum since the stabilizer is open.
Maximality gives the lattice stabilizer and a lattice basis gives
conjugacy. This accounts for the split centre, whose scalar
uniformizer acts trivially on the reduced building.

Let $\mathcal P:=\prod_v P_v$ be a coherent parahoric family. With
absolute Weyl exponents $m'_j$, put
$A_S:=\prod_j\frac{m'_j!}{(2\pi)^{m'_j+1}}$. The table lists the absolute
types, including the multiplicities of the exponents.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Type & $S$ and parameter & $\dim S/2$ & Weyl exponents\\
\midrule
I & $\mathrm{Spin}_{2r}$, $2r=a$
  & $r(2r-1)/2$ & $1,3,\ldots,2r-3,\ r-1$\\
II & $\mathrm{Spin}_{2r}$, $r=a$
  & $r(2r-1)/2$ & $1,3,\ldots,2r-3,\ r-1$\\
III & $\Sp_{2r}$, $r=a$
  & $r(2r+1)/2$ & $1,3,\ldots,2r-1$\\
IV & $\mathrm{SU}_n$, $n=ad_0$
  & $(n^2-1)/2$ & $1,2,\ldots,n-1$\\
\bottomrule
\end{tabular}
\end{center}
For I--III put $\mathcal D_{\rm out}:=1$, $s_S:=0$, using
Lemma~\ref{lem:hyper} in the orthogonal cases. In IV put
$n:=ad_0$, $u:=n/2$ and $\mathcal D_{\rm out}:=D_E/D_F^2$.
The quasi-split relative system $C_u$ has $2u(u-1)$ short roots
$\pm e_i\pm e_j$ and $u-1$ short simple roots. Hence
$s_S:=2u(u-1)+(u-1)=(u-1)(2u+1)=(n-2)(n+1)/2$
by \cite[\S\S 0.3--0.4]{Pra}. Equivalently the pinned involution
on $\mathfrak{sl}_{2u}$ fixes $\mathfrak{sp}_{2u}$ of codimension
$4u^2-1-u(2u+1)$.

Let $M_v$ be the connected reductive quotient of the smooth
parahoric and $\mathfrak M_v$ the reference special quotient
of the quasi-split inner form, hyperspecial where available. Put
$q:=q_v:=\#\kappa_v$, $d_*:=\dim\mathfrak M_v$,
$\rho(M):=|M(\F_q)|q^{-\dim M}$ and
\[
 \alpha_v:=(d_*-\dim M_v)/2,\qquad
 e_v(P_v):=\frac{q^{(\dim M_v+d_*)/2}}{|M_v(\F_q)|}
          =\frac{q^{\alpha_v}}{\rho(M_v)} .
\]
This reciprocal volume is \cite[Proposition~2.10(iii), p.~106]{Pra}
(the pointer to (ii) on p.~114 is a misprint). For
$C_\infty:=S(F_\infty)\mathcal P$, the volume of each double
class is its reciprocal stabilizer weight times the volume of
$C_\infty$. Thus Prasad's weighted identity
\cite[\S 4.2, equation $(*)$, pp.~113--114]{Pra}, with rational
form measure $\omega^*$ and $\tau(S)=1$, gives
\begin{equation}\label{eq:mass}
 \mass(S,\mathcal P)
 =\frac{D_F^{\dim S/2}\tau(S)}{\operatorname{vol}_{\omega^*}(C_\infty)}
 =D_F^{\dim S/2}A_S^e\mathcal D_{\rm out}^{s_S/2}
       \prod_{v<\infty}e_v(P_v).
\end{equation}
For a single copy of the original simple variety the first three
powers of $D_F$ are $14,60,68$. In Type IV with $n=8$ the
discriminant factor is
\[
                  D_F^{63/2}(D_E/D_F^2)^{27/2}
                         =D_F^{9/2}D_E^{27/2}.
\]
For $r_v:=\operatorname{rank}_{F_v^{\rm nr}}S$, Prasad
\cite[Proposition~2.10(iv), p.~106]{Pra} and Borel--Prasad
\cite[\S 7.4(a)(3)--(4)]{BP} give $e_v(P_v)>1$ everywhere and
\begin{equation}\label{eq:growth}
 e_v(P_v)\ge q_v^{r_v+1}/(q_v+1)
\end{equation}
if $S$ is not quasi-split over $F_v$, if $P_v$ is not special, or
if $S$ splits over $F_v^{\rm nr}$ and $P_v$ is not hyperspecial.
For $P'\subset P$ the same Haar measure gives
$e_v(P')=e_v(P)[P:P']$. For incident faces the index is that of
the corresponding parabolic in the finite reductive quotient.

All finite reductive quotients in the tables are given \emph{up
to central isogeny over $\F_{q_v}$}. Indeed, for a central isogeny
$M_1\to M_2$ with finite multiplicative kernel $C$, Lang's theorem
and the flat cohomology sequence give
\[
 \frac{|M_1(\F_q)|}{|M_2(\F_q)|}
 =\frac{|C(\F_q)|}{|H^1_{\rm fppf}(\F_q,C)|}=1 .
\]
On the prime-to-characteristic part Frobenius minus one has kernel
and cokernel of equal order. On the primary part in the residue
characteristic both groups are trivial by Kummer theory over a
perfect splitting field and descent, since the split kernel has
only the identity point there. Dimensions agree as well. Thus the
counts, $\rho$ and $e_v$ are exact, also for spin groups at $2$.

Write $D_j^+$ for split $\mathrm{SO}_{2j}$, $C_j$ for $\Sp_{2j}$
and $U_b$ for the unitary group over the residue field. Omit factors
of rank zero. The finite classical group orders give the following factors.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
$M$ & $\dim M$ & $\rho(M)$\\
\midrule
$D_j^+$ & $j(2j-1)$
 & $(1-q^{-j})\prod_{k=1}^{j-1}(1-q^{-2k})$\\
$C_j$ & $j(2j+1)$
 & $\prod_{k=1}^j(1-q^{-2k})$\\
$\SL_b$ & $b^2-1$
 & $\prod_{k=2}^b(1-q^{-k})$\\
$U_b$ & $b^2$
 & $\prod_{k=1}^b(1-(-1)^kq^{-k})$\\
$\mathrm{SU}_b$ & $b^2-1$
 & $\prod_{k=2}^b(1-(-1)^kq^{-k})$\\
\bottomrule
\end{tabular}
\end{center}

For a restriction of scalars $\operatorname{Res}_2$ from the
quadratic residue extension one doubles the dimension and
evaluates $\rho$ at $q^2$. Products multiply the factors.
By deletion of an affine node \cite[\S\S 2.4--2.7]{Pra}, split
$D_r$ gives $D_r^+$ at the four ends and $D_i^+\times D_{r-i}^+$
for $2\le i\le r-2$. Split $C_r$ gives $C_i\times C_{r-i}$ for
$0\le i\le r$. Here $d_*=\dim S$.

\subsubsection*{Quaternion division places}
Over the unramified quadratic extension $k_2/F_v$ with involution
$\sigma$, realize the division algebra by
\[
 R:=\begin{pmatrix}0&\varpi\\1&0\end{pmatrix},\qquad
 z\longmapsto\diag(z,\sigma z)\quad(z\in k_2),
\]
where $\varpi$ is a uniformizer of $F_v$. Quaternion conjugation is
adjoint to the standard alternating matrix $J_2$. Order the
hyperbolic basis antidiagonally. The split form is $A\otimes J_2$
with opposite paired entries of $A$ in II and equal ones in III.
Since $R^tJ_2R=-\varpi J_2$, descent by $(1\otimes R)\sigma$
acts projectively and squares to a scalar. It sends the exponent
pair $(x_j,-x_{r+1-j})$ to $(1-x_{r+1-j},x_j)$. Subtracting the
common $1/2$ gives $x_j\mapsto\tfrac12-x_{r+1-j}$.

Substitution in $x_i-x_{i+1}$ and the end functions
$1-x_1-x_2,x_{r-1}+x_r$ in type $D$, or $1-2x_1,2x_r$ in type $C$,
preserves the alcove and pairs nodes $i\leftrightarrow r-i$.
In $\widetilde D_r$ the two end pairs are $\{0,r\},\{1,r-1\}$.
Delete a Frobenius orbit \cite[\S 3.5.2]{Tits}. Each end pair
in $D$ leaves a reversed $A_{r-1}$ chain. The other pairs leave
exchanged outer components when present and a reversed
$A_{r-2i-1}$ chain. Modulo the surviving roots, the two omitted
affine gradients satisfy one invariant positive relation. Frobenius
interchanges them and thus acts by $-1$ on their one-dimensional
span in the quotient. The residual central torus is $U_1$, giving
$U_b$ together with $\mathrm{SU}_b$ up to central isogeny.
Deleting the fixed middle vertex leaves only exchanged components.
This descent is unramified also at $2$.

Thus II gives $U_r$ for $i=0,1$ and $\Res_2 D_i^+\times U_{r-2i}$
otherwise. Type III gives $\Res_2 C_i\times U_{r-2i}$ throughout.
For $r=8$ subtract the dimensions $2i(2i\mp1)+(8-2i)^2$
(with the two separate end entries in II) from $120,136$ respectively
and halve. The resulting exponents are $[28,28,46,43,32]$ and
$[36,47,50,45,32]$.
\begin{center}\small
\begin{tabular}{@{}clrrlrr@{}}
\toprule
$i$ & II & $\dim M_i$ & $\alpha_i$ & III & $\dim M_i$ & $\alpha_i$\\
\midrule
0 & $U_8$ & 64 & 28& $U_8$ & 64 & 36\\
1 & $U_8$ & 64 & 28& $\operatorname{Res}_2 C_1\times U_6$ & 42 & 47\\
2 & $\operatorname{Res}_2D_2^+\times U_4$ & 28 & 46& $\operatorname{Res}_2 C_2\times U_4$ & 36 & 50\\
3 & $\operatorname{Res}_2D_3^+\times U_2$ & 34 & 43& $\operatorname{Res}_2 C_3\times U_2$ & 46 & 45\\
4 & $\Res_2 D_4^+$ & 56 & 32 & $\Res_2 C_4$ & 72 & 32\\
\bottomrule
\end{tabular}
\end{center}
For fixed rank the finite products $\rho$ are bounded above and
away from zero for $q\ge2$. The index identity extends the lower
bounds $\gg q^{28}$ and $\gg q^{32}$ to all faces. In III the
lattice $\bigoplus_{j=1}^4(e_j\OO_\Delta\oplus
f_j\Pi^{-1}\OO_\Delta)$ in four quaternionic hyperbolic planes
has quotient $\Res_2 C_4$ at its parahoric, with $\Pi$ a division
uniformizer \cite[\S 8, (8.3)--(8.9)]{GHY}. Its factor is
$q^{32}\prod_{k=1}^4(1-q^{-4k})^{-1}$, whereas the self-dual
vertex gives $q^{36}/\rho(U_8)$. The exponent $32$ is sharp since
$\displaystyle\lim_{q\to\infty} q^{-4}\prod_{k=1}^4(1-q^{-4k})^{-1}=0$.

\subsubsection*{Unitary places}
The Albert--Riehm--Scharlau criterion
\cite[Ch.~I, Theorem~3.1(2) and \S 3.B]{KMRT} gives
$\operatorname{Cor}_{E/F}[D]=0$. Its local invariant is the sum
of the invariants above $v$. At a nonsplit place this is the single
invariant of $D_w$, so $D_w$ splits. At a split place the two
algebras are opposite.

At a split place of division index $t\mid d_0$ write $j:=n/t$.
Then $S(F_v)=\SL_j(\Delta)$ in reduced norm notation. At a
lattice vertex reduction of the norm on units is the residue
norm of the determinant, by elementary matrices and diagonal units.
Every element in the finite kernel lifts to the norm kernel.
Indeed correct the principal-unit error by a diagonal entry in
an unramified maximal subfield, using surjectivity of the residue
trace on successive unit quotients and completeness. Thus the
quotient is the norm-determinant kernel in
$\Res_{\F_{q^t}/\F_q}\GL_j$ \cite[Remark~2.11]{Pra}. Over the
algebraic closure this is the connected product-determinant-one
group of $t$ factors. Its dimension is $tj^2-1$ and its order
$|\GL_j(\F_{q^t})|/(q-1)$. Hence
\[
 e_v=q^{n^2(1-1/t)/2}(1-q^{-1})\prod_{k=1}^j(1-q^{-tk})^{-1}.
\]
For $n=16$, $t=2$ the exponent is $64$.

At an unramified inert place use the paired basis. The orbit involution
on the affine $A_{2u-1}$ diagram is $i\mapsto-i$. The two end
vertices give $\mathrm{SU}_{2u}$, and the intermediate vertices
give, up to isogeny,
\[
            \mathrm{SU}_{2i}\times\mathrm{SU}_{2u-2i}\times U_1,
                       \qquad 1\le i<u .
\]
At an unramified hyperspecial place, split or inert, the local
factor is
\[
               \prod_{j=2}^n(1-\chi(v)^jq^{-j})^{-1},
\]
where $\chi$ is the quadratic character of $E/F$.
Indeed the orbit $\{i,2u-i\}$ leaves two reversed chains and the
same sign action on the torus. At an inert hyperspecial vertex
pair $(1-q^{-2k})(1+q^{-(2k+1)})<1$ for $1\le k<u$.
Together with $1-q^{-2u}<1$ this proves $\rho(\mathrm{SU}_{2u})<1$.

At a ramified quadratic place the extension stays ramified over
$F_v^{\rm nr}$. Restriction to the paired torus gives the reduced
system $C_u$ and the full relative rank $u$ already over $F_v$,
so Frobenius fixes the relative apartment. By
\cite[Lemma~2.7]{Pra} the additional gradient is the negative
highest short root. This calculation has no tameness restriction,
including at wildly ramified $v\mid2$. The gradients are
$-e_1-e_2$, $e_i-e_{i+1}$ for $1\le i<u$, and $2e_u$.
The reference dimension is $d_*=u(2u+1)$.
Deleting vertex $0$ or $1$ gives $C_u$, and deleting a vertex
$2\le i\le u$ gives $D_i^+\times C_{u-i}$. Hence
\[
 e_v=
 \begin{cases}
 \rho(C_u)^{-1},&i=0,1,\\[2pt]
 \displaystyle
 \frac{q^{i(2u-2i+1)}}{\rho(D_i^+)\rho(C_{u-i})},
                      &2\le i\le u .
 \end{cases}
\]
For $\mathrm{SU}_8$ this gives the following exact table.

\begin{center}
\small
\begin{tabular}{@{}clrr@{}}
\toprule
$i$ & $M_i$ & $\dim M_i$ & $\alpha_i$\\
\midrule
0 & $C_4$ & 36 & 0\\
1 & $C_4$ & 36 & 0\\
2 & $D_2^+\times C_2$ & 16 & 10\\
3 & $D_3^+\times C_1$ & 18 & 9\\
4 & $D_4^+$ & 28 & 4\\
\bottomrule
\end{tabular}
\end{center}

The powers are $[0,0,10,9,4]$. The quotients here are the
connected reductive quotients of the smooth parahoric group
schemes. This convention applies also at residue characteristic
$2$. In particular the ramified factors preserve the entire
discriminant contribution
\begin{equation}\label{eq:allg-unitary-disc}
 \mathcal D_{\rm out}^{s_S/2}
       \prod_{v\mid\mathfrak d_{E/F}}e_v
 \ \ge\ (D_E/D_F^2)^{(n-2)(n+1)/4},
\end{equation}
where $\mathfrak d_{E/F}$ is the relative discriminant. Its
wild valuations remain in the right-hand side.

\subsection{Central coverings, the unitary determinant and finiteness}

We now compare \eqref{eq:mass} with the individual masses bounded
in Proposition~\ref{prop:separation}. In III the group is already
simply connected. In I and II the kernel of $\pi$ is $\mu_2$.
For the boundary $\partial:G(F_v)\to F_v^\times/F_v^{\times2}$
put $t_v:=[H_v:\pi P_f]=|\partial H_v|$ by Lemma~\ref{lem:facet}.

Kottwitz's relative formula \cite[(5.1.1), p.~625]{Kot84}
and the simply connected theorem \cite[Theorem~1]{Kot88} give $\tau(G)/\tau(S)=2/1$.
Indeed the dual centre is the constant character module $\Z/2$
of the kernel. Its first cohomology has trivial localisation kernel
since any nontrivial quadratic extension has an inert place.
Use one rational invariant top form $\omega$ on $G$ and its
pullback $\pi^*\omega$ on $S$. The covering is locally an analytic
isomorphism in characteristic zero. Each point of $\pi P_f$ has
exactly two lifts in $P_f$. Integrating on injectivity neighbourhoods
therefore gives
\[
 |\pi^*\omega|_v(P_f)=2|\omega|_v(\pi P_f),\qquad
 |\omega|_v(H_v)=\frac{t_v}{2}|\pi^*\omega|_v(P_f).
\]
This includes $v\mid2$, with the Jacobian in the pullback.
At infinity the compact connected real groups are covered
surjectively, so the ratio of real volumes is $2^e$. The discriminant
normalizations cancel in the ratio. Consequently
\begin{equation}\label{eq:spin}
 \mass(G,H)=2^{e+1}D_F^{\dim S/2}A_S^e
             \prod_{v<\infty}\left(e_v(P_f)\frac2{t_v}\right).
\end{equation}

At a split hyperspecial vertex the full stabilizer is the integral
group. In the extended affine Weyl group the vertex stabilizer
injects by linear parts into the finite Weyl group, and the reflections
through the vertex already realize this group. The torus kernel
of the apartment action is its maximal bounded subgroup.
The similitudes in Section~\ref{sec:orders} transport the standard
vertex and lift to automorphisms of the cover fixing $\mu_2$.
At the standard vertex the split Chevalley covering gives a flat
boundary in
$H^1_{\rm fppf}(\OO_v,\mu_2)=\OO_v^\times/\OO_v^{\times2}$,
which injects into the field square classes. On the plane $xy$ the
product of reflections in $(z,1)$ and $(1,1)$ is
$\diag(z,z^{-1})$ with spinor norm $z$. For every unit this product
is integral, also at $2$.

Thus $t_{\rm hs}=2$ at odd places. At a dyadic place write
$d_v:=[F_v:\Q_2]$. By the logarithm on deep units and the structure
theorem the pro-$2$ part of the units is a finite cyclic torsion
group containing $-1$ times $\Z_2^{d_v}$. Thus $t_{\rm hs}=2^{d_v+1}$
where available. Valuation adds a factor two for the full square
classes, so $t_v\le4$ at odd places and
\[
 \prod_{v\mid2}2/t_v\ge 2^{-\sum_{v\mid2}(d_v+1)}\ge2^{-2e}.
\]
For split $D_r$, $r\ge4$, the finite group order gives
$e_{\rm hs}^{-1}\ge(1-2^{-4})(1-\sum_{j\ge1}4^{-j})=5/8$.
Thus $e_{\rm hs}\le8/5<2$, whereas a nonhyperspecial facet has
$e_v(P_f)\ge32/3>2e_{\rm hs}$ by \eqref{eq:growth}.
This exceeds the possible loss $t_v/t_{\rm hs}\le2$.

In IV put $T_1:=U_1(E/F)$ and let $\delta:G\to T_1$ be the reduced
determinant with kernel $S$. Use $\mathbb A_{F,f}$ for the finite
adeles of $F$. To avoid any rational lifting assumption, first
take classes modulo $\delta G(F)$ on the left and $\delta H$ on
the right in $\delta G(\mathbb A_{F,f})$. Fix a representative
$\delta b$ and put $P_b:=S(\mathbb A_{F,f})\cap bHb^{-1}$ and
$J:=\delta G(F)\cap\delta H$. The corresponding classes are represented
by $sb$ with $s\in S(\mathbb A_{F,f})$. For $j\in J$ choose
$\gamma_j\in G(F)$ and $h_j\in H$ both lifting $j$. On
$S(F)\backslash S(\mathbb A_{F,f})/P_b$ the action is
\[
                  [s]\longmapsto[\gamma_j s b h_j^{-1}b^{-1}].
\]
The lifts normalize the respective left and conjugated right groups.
Changing lifts acts by those groups and multiplying lifts gives
the group law. Two representatives give the same $G$-class exactly
when their $S$-classes lie in one orbit, by taking determinants of
a double-coset relation. The determinant maps the stabilizer of
$sb$ onto the stabilizer of $[s]$ in $J$, with kernel
$S(F)\cap sP_bs^{-1}$. Hence the mass above $\delta b$ equals
$\mass(S,P_b)/|J|$ by orbit-stabilizer. This numerator is independent
of $b$, since conjugation on traceless matrices has determinant one
after splitting.

Compactness forces zero valuations for $J$ at all finite places,
including both members of a split pair. All archimedean absolute
values are one, so $J\subset\mu(E)$ by Kronecker's theorem.
Put $X(l):=\max\{j\ge1:\varphi(j)\le l\}$ with Euler's totient
$\varphi$. Since $[E:\Q]\le2s$, the identity fibre $b=1$ alone gives
\[
             \mass(G,H)\ge\mass(S,S\cap H)/X(2s).
\]
This bound holds independently of rational surjectivity of $\delta$.

\begin{theorem}\label{thm:m1}
For fixed $s,d\ge1$, the algebras $\End^0_K(X)$ of $s$-dimensional
abelian varieties over number fields of degree at most $d$ represent
only finitely many $\Q$-isomorphism classes.
\end{theorem}
\begin{proof}
Return to the blocks of $X$. The relations
$2\dim X_i=n_{D_i}d_i^2[E_i:\Q]$ and $\sum_i m_i\dim X_i=s$
bound the ranks, centre degrees and multiplicities. Thus the positive
archimedean factors range over a finite set. For one block let
$J_i$ consist of the odd places satisfying at least one of the three
conditions of \eqref{eq:growth}. At the other odd orthogonal places
the spinor correction is one. Combining the dyadic estimate, the
unitary lower bound, \eqref{eq:mass} and Proposition~\ref{prop:separation}
gives a constant $c(s)>0$ with
\[
 C(s,d)\ge\mass(G_i,H_i)\ge c(s)D_F^{\dim S/2}
 \mathcal D_{\rm out}^{s_S/2}
       \prod_{v\in J_i}\frac{q_v^{r_v+1}}{2(q_v+1)} .
\]
Every displayed local factor exceeds one since $r_v\ge4$.
Each exceptional norm is bounded separately. At quaternion division
places the hyperbolic rank is $a/2$ instead of the absolute rank $a$.
In split-centre IV a division index $t>1$ gives rank $n/t-1$
instead of $n-1$. These inner forms are not quasi-split. Ramified
quadratic places, even special ones, are controlled by
\eqref{eq:allg-unitary-disc}.

Hermite--Minkowski gives finite lists of $F$ and $E$ since
$D_E=D_F^2\mathcal D_{\rm out}$ in IV and $s_S>0$ there.
The Brauer invariants are supported at finitely many possible
places including infinity, with denominators dividing $d_i$.
Brauer--Hasse--Noether and uniqueness of the division representative
give finitely many $D_i$. Taking the bounded matrix sizes and products
proves the assertion.
\end{proof}

Fix a finite set $\Sigma(s,d)$ of rational primes containing $2$,
the primes below all possible exceptional places just bounded and
all divisors of centre discriminants in the finite list. Outside
this uniform set the local coefficient algebras split over their
centres and the simply connected inverse images are hyperspecial.

\section{Noncommutative integral order control and bounded polarizations}
\label{sec:orders}

\subsection{Operators supported at one place and the original order}

Restore the global notation of Section~\ref{sec:genus}. Put
$B:=m_{2h}C(s,d)$. The action of $H$ on its left cosets modulo
$K_L$ has image of order dividing $B!$ by Proposition~\ref{prop:separation}.
Its kernel lies in $K_L$. In particular $x^{B!}\in K_L$ for $x\in H$.
Embed a local factor by the identity elsewhere. Subtracting the
global identity from $x^{B!}$ produces an additive operator supported
only on this factor and preserving $L_{Z,p}$. This allows us to
separate places even on a coupled lattice.

\subsubsection*{Hyperspecial places}
Take $p>\max(2,B)$ outside $\Sigma(s,d)$. By
Lemma~\ref{lem:hyper} the forms are hyperbolic, and the derived
groups are unramified quasi-split with at least four hyperbolic
pairs. We transport the hyperspecial vertex and a maximal matrix
order together. In split general linear groups take a lattice basis
and its inverse adjoint in the paired component. Otherwise take
an apartment containing the standard and the given vertices.
Strong transitivity moves it to the standard apartment fixing the
standard vertex \cite{Tits}. In the unitary case pass to the
absolute apartment over the unramified splitting field, where the
paired coordinates are $x_i,-x_i$. Hyperspeciality persists by
base change of the reductive model. In every case integrality on
roots gives $x_i\pm x_j\in\Z$ for $i\ne j$. Thus all $x_i$ lie in
$\Z+\varepsilon$ for one $\varepsilon\in\{0,1/2\}$. The paired
diagonal entries
\[
                 \diag(\varpi^{\varepsilon+x_i},
                       \varpi^{\varepsilon-x_i})
\]
give a rational similitude of multiplier $\varpi^{2\varepsilon}$.
Up to inversion it translates by the prescribed displacement and
acts by inner conjugation on the coefficient algebra. Transport the
standard order by this same conjugation.

Let $R_v$ denote $\OO_{F_v}$ or the unramified quadratic
integer algebra, allowing the split product of two copies of
$\OO_{F_v}$. Write $*$ for the identity or the quadratic
involution. Index a hyperbolic basis by
$\pm1,\ldots,\pm l$, where $l\ge4$, and put
$h_i:=\langle e_i,e_{-i}\rangle\in\{1,-1\}$. For $|i|\ne|j|$ use the additive unipotent subgroups
\[
 \{1+X_{ij}(z):z\in R_v\},\qquad
 X_{ij}(z):=zE_{ij}-(h_i/h_j)z^*E_{-j,-i}.
\]
The reflected term is the adjoint of the first and
$X_{ij}(z)X_{ij}(z')=0$. Hence these are determinant-one isometries
with addition as group law. They belong to the hyperspecial group,
in the orthogonal case by the split elementary root lift to Spin.
In split IV the first projection is
$I+z_1E_{ij}-z_2E_{-j,-i}$, a product of two commuting root
elements. The difference from the identity has rank two at
$z=(1,1)$. The additive parameter group is pro-$p$, so its image on
the cosets is trivial. Every supported difference preserves $L_{Z,p}$.

For $i\ne k$ choose $j$ with $|j|$ different from $|i|$ and
$|k|$. Matrix multiplication gives the exact identity
\begin{equation}\label{eq:allg-root}
                      X_{ij}(z)X_{jk}(1)=zE_{ik}.
\end{equation}
Both mixed terms vanish, and the product of the two reflected
terms can occur only for $i=k$. Thus \eqref{eq:allg-root}
also holds for $k=-i$. Multiplication by $E_{ki}$ supplies
the diagonal entries. In the split unitary ring one takes
$z=(z_1,0)$ and $z=(0,z_2)$ to obtain the two factors separately.

These operators generate the full standard maximal matrix
order, including its central idempotents. Transporting back
and combining the places gives a maximal order $\mathcal M_p$
with
\[
                            \mathcal M_pL_{Z,p}=L_{Z,p}
\]
at every sufficiently large $p$. The local error exponent
$c_p$ is exactly zero there.

\subsubsection*{The remaining primes}
Fix one of the finitely many other primes $p$. At each local block
write $\mathcal A$ for the coefficient algebra including both
components for a split unitary centre, and $G_v$ for its connected
group over $F_v$. Theorem~\ref{thm:m1} and Lemma~\ref{lem:hyper}
leave only finitely many such pairs up to isomorphism. Indeed,
after Morita reduction complementary isotropic bases give a standard
hyperbolic matrix for each sign. At split unitary places the involution
identifies the second algebra with the opposite of the first and
becomes exchange.

Choose first one representative $H_v^{\rm std}$ per conjugacy class
of maximal compacts, a finite choice by the argument after
Lemma~\ref{lem:facet}. In each matrix component take the sum of the
finite orbit of a full right $\OO_\Delta$-lattice. Its endomorphism
order is maximal by a lattice basis \cite{Reiner}. This specifies
one product order $\mathcal M^{\rm std}$ per representative. For
$H_v=g^{-1}H_v^{\rm std}g$ use $\mathcal M:=g^{-1}\mathcal M^{\rm std}g$.
By compact maximality
$H_v=G_v(F_v)\cap\mathcal M^\times$. Put
$H_v(r):=H_v\cap(1+p^r\mathcal M)$ and $r_0:=2+v_p(B!)$.

\begin{lemma}\label{lem:allg-congruence}
With the single-place embedding in $H$, one has
$H_v(r_0)\subset K_L$.
\end{lemma}

\begin{proof}
For $a\in p^j\mathcal M$, $j\ge2$, the $k$th terms of the logarithm
of $1+a$ and the exponential of $a$ lie in
$p^{kj-(k-1)}\mathcal M\subset p^{j+k-1}\mathcal M$, since
$v_p(k),v_p(k!)\le k-1$. Both series converge and are inverse by
the one-variable identities in the commutative algebra of the
argument. Depth two is sharp for this uniform assertion at $2$,
since $-1\in1+2\Z_2$ has zero logarithm. For $x\in H_v(r_0)$ put
\[
 z:=\log(x)/B!\in p^2\mathcal M,\qquad y:=\exp z\in1+p^2\mathcal M .
\]
Then $y^{B!}=x$. Continuity of the adjoint and $x^\dagger=x^{-1}$
in the same ball give $(\log x)^\dagger=-\log x$, even if
$\mathcal M^\dagger\ne\mathcal M$. Thus $y^\dagger=y^{-1}$.
In orthogonal type an element of the order has integral reduced
characteristic coefficients, since its eigenvalues after splitting
are integral. Expanding the norm at $1$ gives
$\Nrd(y)\in(1+p^2\OO_{F_v})\cap\{\pm1\}=\{+1\}$.
Even under wild ramification $2\notin4\OO_{F_v}$ at $2$.
Thus $y\in H_v$ and the coset action proves the claim. No division
by the representation dimension occurs, including when $p\mid2g$
for a variety of dimension $g$.
\end{proof}

\begin{lemma}\label{lem:span}
The differences $x-1$ for $x\in H_v(r_0)$ span $\mathcal A$ over $\Q_p$.
\end{lemma}
\begin{proof}
The subgroup is open in the rational points of
$\Res_{F_v/\Q_p}G_v$. A regular function vanishing on it has zero
Taylor series at the identity by smooth \'etale coordinates, the
local inverse function theorem and uniqueness of convergent power
series on a ball. The local ring injects into its completion.
The germ therefore vanishes and the group is geometrically irreducible
by smoothness and connectedness. This proves Zariski density, also
over $\overline{\Q}_p$ by expanding coefficients in a basis of a
finite extension.

After this extension each embedding $\sigma:F_v\hookrightarrow
\overline{\Q}_p$ gives an independent group factor. In I--III
its matrix component carries the irreducible standard orthogonal
or symplectic representation, also after splitting a quaternion
algebra. In IV the two embeddings of the quadratic algebra over
one $\sigma$ give the standard and contragredient modules of the
same $\GL_n$, distinguished by central characters $z$ and $z^{-1}$.
Distinct $\sigma$ give modules nontrivial on different factors.
Density preserves irreducibility and inequivalence on restriction
to the open subgroup.

Burnside's theorem gives surjectivity of its group algebra onto
each matrix factor. The maximal two-sided kernels are distinct,
since a matrix algebra has only one simple module up to isomorphism.
They are pairwise comaximal and the Chinese remainder theorem gives
surjectivity onto the product. The span of differences is an ideal
by $h(x-1)=(hx-1)-(h-1)$ and its right analogue. Its projection
to every factor is nonzero, hence it is the entire product. Descend
the equality of dimensions to $\Q_p$.
\end{proof}

For each chosen pair select $\dim_{\Q_p}\mathcal A$ independent
differences and let $D'_v$ be their column matrix in a $\Z_p$-basis
of the chosen order. The adjugate gives
\[
 p^{v_p(\det D'_v)}\mathcal M\subset
            \sum_{x\in H_v(r_0)}\Z_p(x-1).
\]
Simultaneous conjugation transports the basis and retains the
exponent. Take $c_p$ to be the maximum over the finite list at
$p$. By Lemma~\ref{lem:allg-congruence} all supported operators
on the right preserve $L_{Z,p}$. Combining the local orders over
all blocks and places gives, with $c_p:=0$ at the large primes,
\begin{equation}\label{eq:sand}
 b_0:=\prod_p p^{c_p},\qquad \mathcal L^+:=\mathcal M_pL_{Z,p},
 \qquad b_0\mathcal L^+\subset L_{Z,p}\subset\mathcal L^+ .
\end{equation}

\subsubsection*{Intersection with rational coordinates}
The extended lattice splits by central idempotents since adjoining
one to a maximal order gives a finite overorder. At a place $w$
of a simple centre above $p$ write $D_w\simeq M_r(\Delta)$,
$t:=\operatorname{ind}\Delta$, $k:=n_Dr$, so $rt=d_0$.
A left regular matrix module consists of $r$ columns. Thus the
block of rational homology of $Z(X)$ is $U\otimes_\Delta S$ with
$U:=\Delta^{8m_i r\times1}$ a right space and
$S:=\Delta^{1\times k}$ a left space. For this paragraph put
$O:=\OO_\Delta$. The local maximal order is $\End_O(\mathcal B)$
for a full right lattice $\mathcal B\subset U$, by saturating any
right lattice under the order and using maximality.

\begin{lemma}\label{lem:intersection}
There is a full left $O$-lattice $N\subset S$ of rank $k$ with
$\mathcal L^+_{i,w}=\mathcal B\otimes_O N$. For every right
subspace $W\subset U$,
\[
 (\mathcal B\otimes_O N)\cap(W\otimes_\Delta S)
                =(\mathcal B\cap W)\otimes_O N .
\]
The right lattice $\mathcal B\cap W$ is full in $W$.
\end{lemma}
\begin{proof}
Full one-sided lattices are free. Projection to a nonzero coordinate
has image a fractional one-sided ideal generated by an element of
least valuation. Lift the generator to split off a free summand
and induct on the kernel. In a right basis $b_\alpha$ of $\mathcal B$
the diagonal matrix units split the extended lattice into rows
$b_\alpha\otimes N_\alpha$. The two opposite matrix units between
any two rows show that their lattices coincide as subsets of $S$.
Diagonal entries in $O$ make the common row $N$ a left lattice.
A left basis of $N$ identifies both sides of the intersection
identity with $(\mathcal B\cap W)^k$. Clearing central denominators
on a basis of $W$ proves fullness.
\end{proof}

Return to $X/K$ of dimension $s$ and degree bound $d$, with
$\OO,\mathcal D$ as in the introduction.

\begin{theorem}\label{thm:m2}
For $s,d\ge1$ there is a positive integer $b(s,d)$ such that for
every $s$-dimensional $X/K$ with $[K:\Q]\le d$ and every maximal order $\RR$ containing $\OO$ in
$\mathcal D$ one has
\[
 [\RR:\OO]\mid b(s,d),\qquad b(s,d)\RR\subset\OO\subset\RR .
\]
For every prime $p$ there is a maximal order $\mathcal M_p$ in
$\End^0_K(Z(X))\otimes\Q_p$ with $b(s,d)\mathcal M_p L_{Z,p}\subset L_{Z,p}$.
\end{theorem}
\begin{proof}
Take $T:=T_X$ and intersect \eqref{eq:sand} with the first
rational copy of $X$. The product lattice meets it in $T_p$.
By Lemma~\ref{lem:intersection} the extended intersection $T_p^+$
is stable under the product $\RR_p^0$ of the endomorphism orders
of the lattices $\mathcal B\cap W$ for these coordinates. They
are maximal in the corner algebras since $W$ has dimension $m_i r$
over $\Delta$. We have $T_p\subset T_p^+\subset b_0^{-1}T_p$,
hence $b_0\RR_p^0T_p\subset T_p$. The coordinate projectors need
not preserve $\mathcal B$.

By the factorization criterion in Proposition~\ref{prop:genus},
$\OO=\mathcal D\cap\End_\Z(T)$ in $\End_\Q(V_X)$. Tensor the
kernel of the difference map from the direct sum of these two
groups to the ambient space with flat $\Z_p$. This gives exactly
\[
 \OO_p=\{x\in\mathcal D_p:xT_p\subset T_p\}\supset b_0\RR_p^0 .
\]
Choose any maximal order $\RR\supset\OO$ \cite{Reiner}. The two
maximal orders $\RR_p,\RR_p^0$ are locally conjugate by right
lattice bases. Inner conjugation has determinant one after splitting,
by cancellation of left and inverse right determinants, and hence
also under restriction of scalars. Equality of covolumes gives
\[
 [\RR_p:\OO_p][\OO_p:b_0\RR_p^0]
    =[\RR_p:b_0\RR_p^0]=p^{c_p\dim_\Q\mathcal D}.
\]
Consequently $[\RR:\OO]\mid b_0^{\dim_\Q\mathcal D}\mid b_0^{4s^2}$
by the faithful action on $V_X$. Take $b(s,d):=b_0^{4s^2}$.
It kills $\RR/\OO$ and preserves \eqref{eq:sand} with the same
zero valuations at large primes.
\end{proof}

\subsection{Central ideal compensation and bounded polarizations}

We give a separate application of Theorems~\ref{thm:m1} and
\ref{thm:m2}. Retain the notation of Section~1 for a marking,
its fixed fields $F_i$ and the dual lattice $S=T^\#$.
In this subsection $b:=b(s,d)$ and $M:=M(s,d)$.

\begin{theorem}\label{thm:m3}
For fixed $s,d$ there are a finite list of marked pairs
$(\RR,\sigma)$ and integers $M(s,d)\ge1$ and $P(s,d)\ge1$.
Every $s$-dimensional $X/K$ with $[K:\Q]\le d$ admits a $K$-isogeny of degree at most
$b(s,d)^{2s}$ to a maximal-order model $X_*$ with a listed
marking and a $K$-polarization inducing $\sigma$. For every
$s$-dimensional $X_*/K$ with $[K:\Q]\le d$ and such a marking and every integral $K$-polarization $\lambda_0$ inducing
$\sigma$, there exist fractional ideals $\mathfrak i_i(T,\lambda_0)$
of $F_i$ such that
\[
                  M\mathfrak i T\subset S\subset M^{-1}\mathfrak i T .
\]
Both $X_*$ and $X$ admit $K$-polarizations of degree at most $P(s,d)$.
\end{theorem}
\begin{proof}
First $T_X\subset\RR T_X\subset b^{-1}T_X$. The quotient $\RR T_X/T_X$ defines a $G_K$-stable subgroup because the
local operators commute with Galois. Quotienting by it gives a
$K$-isogeny of degree at most $b^{2s}$ to $X_*$, whose multiplier
order contains $\RR$ and thus equals it. To mark this order,
fix a maximal order $R$ on each rational algebra of the finite
list. Choose local conjugators $x_p$ carrying $R_p$ to the new
order, trivial almost everywhere. Glue the $x_p R_p$ to a full
right $R$-ideal. Its left order is the new order. Jordan--Zassenhaus
finiteness \cite{Reiner} gives finitely many such lattice classes
in the rational regular module. A right-module isomorphism there
is left multiplication by a unit, hence gives inner conjugacy of
the left orders.

Only after marking the order choose one rational positive involution
$\sigma$ per model, from a polarized representative. If $\dagger$
is the Rosati involution of a current $K$-polarization $\lambda$,
then both involutions fix the real block idempotents by positivity
and induce conjugation on complex centres, since fixing $i$ would
give negative trace on $i^\dagger i$. They therefore agree on the
centre. Skolem--Noether yields $\sigma(x)=a^{-1}x^\dagger a$.
Squaring gives $a^\dagger=za$ with $z\bar z=1$ central. In the
second kind replace $a$ by $ua$ for $u/\bar u=z$ by Hilbert 90.
In the first kind $z=-1$ would interchange orthogonal and symplectic
types after splitting. Positivity fixes the type at a real place,
where the adjoint is taken for a positive real symmetric or
quaternionic hermitian form. Thus we can take $a^\dagger=a$.

In real coordinates making $\dagger$ conjugate transpose, diagonalize
$a$ unitarily over $\R,\C$ or the Hamilton quaternions. For the
matrix unit $x=E_{ij}$ the trace of $\sigma(x)x$ is a positive
multiple of the eigenvalue ratio $\alpha_i/\alpha_j$. Hence each
block is definite. Weak approximation in $F_i$ supplies a nonzero
central scalar with the required signs at its real places.
After this multiplication $a$ has a positive square root, so
$a=b_1^\dagger b_1$ over $\R$. Since $b_1$ commutes with the
complex structure, $E_\lambda(ax,Jx)=E_\lambda(b_1x,Jb_1x)>0$
for $x\ne0$. Self-adjointness gives alternation. Clearing denominators
of $\lambda a$ now gives an integral $K$-polarization inducing $\sigma$.

Take any such $\lambda_0$ and identify the dual coordinate by
$\lambda_0^{-1}$ before choosing local bases. The lattice $S$ is
stable under $\sigma(\RR)$ by adjointness. The full central integer
ring preserves both $T$ and $S$. Choose a positive integer $b'$
with $b'\RR\subset\sigma(\RR)$ over the finite marked list. Then
$b'\RR S\subset S$.

Apply \eqref{eq:sand} with $b$ to $Z(X_*)$. At $w\mid p$ put
$c:=v_p(b)$, $c':=v_p(b')$ and choose coordinates with
$\RR_w=M_l(\OO_\Delta)$. In those coordinates write
\[
 T_w=\OO_\Delta^l\otimes_{\OO_\Delta}N_1,\qquad
 (\RR S)_w=\OO_\Delta^l\otimes_{\OO_\Delta}N_2 .
\]
Here $N_1,N_2$ are the first rows, with all rows restored by
matrix units. The intersections of the extended lattice with the
first rows of the two rational coordinates have the same left
lattice $N$ by Lemma~\ref{lem:intersection}. Their right lattices
in $\Delta$ are powers $\Pi^\beta\OO_\Delta,\Pi^\gamma\OO_\Delta$
of a division uniformizer. Thus
\[
 p^c\Pi^\beta N\subset N_1\subset\Pi^\beta N,\qquad
 p^c\Pi^\gamma N\subset S_w\cap\mathrm{row}_1\subset N_2
                         \subset p^{-c'}\Pi^\gamma N .
\]
The last inclusion uses $p^{c'}(\RR S)_w\subset S_w$, since
$\RR S$ can properly contain $S$. Conjugation by $\Pi$ normalizes
the order. Thus for $N':=\Pi^{\gamma-\beta}N_1$ we have
$p^cN'\subset N_2\subset p^{-c-c'}N'$. Restore the rows of
$\RR S$ and apply the inclusion in $S$ once more to obtain
\[
 T'_w:=\OO_\Delta^l\otimes_{\OO_\Delta}N',\qquad
 p^{c+c'}T'_w\subset S_w\subset p^{-c-c'}T'_w .
\]

Write $\gamma-\beta=tu_w+j$ with $0\le j<t$.
Since $\Pi^t\OO_\Delta=\varpi_w\OO_\Delta$ and
$pN_1\subset\Pi^jN_1\subset N_1$, replacing $T'_w$ by
$\varpi_w^{u_w}T_w$ costs at most one power of $p$, and none
for $t=1$. Let $\epsilon_p$ and $\epsilon'_p$ be the indicators,
over the whole finite list, of a division index exceeding one and
of ramification of a quadratic centre extension above $p$,
respectively. The error exponent so far is $h_p:=c+c'+\epsilon_p$.

For a split pair $w,\bar w$ of IV the adjoint exchanges the two
central idempotents. Only opposite components pair, so in integral
bases the alternating matrix is
$\left(\begin{smallmatrix}0&A\\-A^t&0\end{smallmatrix}\right)$
with $A$ square and invertible over $\Q_p$. The two dual lattice
indices have equal logarithms $v_p(\det A)$ by inverse transpose.
For their common $\Z_p$-rank $m$ the signed logarithmic index
of $\varpi_w^{u_w}T_w$ relative to $T_w$ is $-mu_w/e(w/p)$,
by the local norm formula. Hence
\[
 \left|m^{-1}\log_p[S_w:T_w]+u_w/e(w/p)\right|\le h_p,\qquad
 |u_w-u_{\bar w}|/e(w/p)\le2h_p .
\]
Use $u_w$ on both components with total error at most $3h_p$.
At inert places the exponent already descends. At ramified places
replace it by $2\lfloor u_w/2\rfloor$ and use half this exponent
over $F_i$. This costs at most one power of $p$, also at $2$.

For each $(T,\lambda_0)$ the resulting exponents on the $F_i$
vanish almost everywhere since $S=T$ almost everywhere and the error
there is zero. They define $\mathfrak i_i(T,\lambda_0)$. The formula
$v_p(M):=3h_p+\epsilon'_p$ has uniformly finite support by
Theorems~\ref{thm:m1} and \ref{thm:m2}. This gives the two claimed
inclusions.

Choose an integral representative $\aaI_i$ of the inverse narrow
class of $M\mathfrak i_i$, from fixed lists of bounded norm.
Integral representatives exist by multiplying by positive integers.
Then $(z_i)=M\mathfrak i_i\aaI_i$ with $z_i\gg0$ at every real
place. For $z:=(z_i)_i$ we have $zT\subset M\mathfrak i T\subset S$,
so $\lambda_0 z$ is integral and positive, with the same adjoint.
Local bases of the projective $\OO_{F_i}$-modules give
\[
 \deg(\lambda_0 z)=[S:zT]\le[M^{-1}\mathfrak i T:zT]
 \le\prod_i\Nm_{F_i/\Q}(M^2\aaI_i)^{m_i\dim_\Q V_{X_i}/[F_i:\Q]} .
\]
Take $P(s,d)$ to be $b^{4s}$ times the maximum of these finitely
many upper bounds. This covers pullback along the original isogeny
as well. If a line bundle over $K$ is desired, pulling back the
Poincar\'e bundle along the graph of the symmetric homomorphism
realizes twice the polarization.
\end{proof}

\section{The common Morita multiplicity lattice, cyclic subgroups, and uniform torsion}
\label{sec:common}

\subsection{The relative position of a cyclic isogeny}

Let $A/K$ be $K$-simple of dimension $g$, with $[K:\Q]\le d$.
Here $D:=\End^0_K(A)$, $E:=Z(D)$ and $d_0^2:=[D:E]$.
Take a finite stable cyclic subgroup $C$ of order $n$ and put
$A':=A/C$, $X:=A\times A'$. The quotient $\phi:A\to A'$ is
defined over $K$. Before choosing any Morita bases identify
$V_{A'}$ with $V_A$ by $\phi_*^{-1}$, transporting the endomorphism
algebra by the same conjugation. Use rational $K$-isogenies to
identify the dual copies as well. Then
\[
 T:=T_A\subset T':=\phi_*^{-1}T_{A'},\qquad T'/T\simeq C,
 \qquad \End^0_K(Z(X))\simeq M_{16}(D).
\]
The quotient of lattices follows from the complex uniformization
and its primary components agree with the Tate comparison. One
may use any $K$-polarization $\lambda$ on $A$ and
$(n\phi^{-1})^*\lambda$ on $A'$, since $[n]$ kills $C$.

Fix a prime $p$ and put $c:=v_p(b(2g,d))$. Theorem~\ref{thm:m2}
applied once to $X$ supplies $\mathcal L^+:=\mathcal M_pL_{Z,p}$
with $p^c\mathcal L^+\subset L_{Z,p}\subset\mathcal L^+$.
Pull back its intersections with the first $A$ and $A'$ coordinates
to $V_{A,p}$ and denote them by $T_1^+,T_2^+$. Thus
\begin{equation}\label{eq:two}
 T_p\subset T_1^+\subset p^{-c}T_p,\qquad
 T'_p\subset T_2^+\subset p^{-c}T'_p .
\end{equation}

For each $w\mid p$ of $E$ choose one identification
$D_w\simeq M_r(\Delta_w)$. Put $t:=\operatorname{ind}\Delta_w$,
$k:=n_Dr$, $O_w:=\OO_{\Delta_w}$, and
\[
 U:=\Delta_w^{r\times1},\qquad
 \widetilde U:=\Delta_w^{16r\times1},\qquad S:=\Delta_w^{1\times k}.
\]
Column times row identifies $V_{A,w}=U\otimes_{\Delta_w}S$.
Stacking the sixteen copies vertically gives
$V_{Z(X),w}=\widetilde U\otimes_{\Delta_w}S$.
By our initial identifications the two inclusions are
$\iota_j\otimes\mathrm{id}_S$ for right-linear coordinate maps
$\iota_j:U\to\widetilde U$. Write the local maximal order as
$\End_{O_w}(\mathcal B)$ and put
$B_{j,w}:=\iota_j^{-1}(\mathcal B\cap\iota_j U)$.
Lemma~\ref{lem:intersection} gives
\begin{equation}\label{eq:common}
                  T_j^+=\bigoplus_{w\mid p} B_{j,w}\otimes_{O_w}N_w
                  \qquad (j=1,2).
\end{equation}
In a basis of $\mathcal B$ the opposite matrix units identify
the row lattices inside $S$. Thus $N_w\subset S$ is the identical
embedded left lattice in both intersections. Neither coordinate
projector nor the entry corresponding to $\phi$ need belong to
$\mathcal M_p$. Even containment of $\End_K(Z(X))\otimes\Z_p$
in $\mathcal M_p$ is unnecessary. Only the extended lattice has
been split by the central idempotents.

Put $P_2:=p^cT_2^+$ and $J:=(P_2+T_1^+)/T_1^+$. This is the
shifted relative position of the two lattices. Denote the residue
degree of $w$ over $p$ by $f(w/p)$ and the ramification index by
$e(w/p)$.

\begin{lemma}\label{lem:quot}
If $J\ne0$, then for some $w\mid p$ it has an elementary abelian
quotient of $\F_p$-dimension $n_Dd_0 f(w/p)$.
\end{lemma}
\begin{proof}
For each $w$ form the finite right $O_w$-module
$R_w:=(p^c B_{2,w}+B_{1,w})/B_{1,w}$. A left basis of $N_w$
identifies the additive functor $-\otimes_{O_w}N_w$ with
$(-)^{\oplus k}$. In particular it is exact and computes sums
inside the rational tensor product. By \eqref{eq:common},
\[
                         J\simeq\bigoplus_{w\mid p}R_w\otimes_{O_w}N_w .
\]
Choose a nonzero $R_w$ and a simple right quotient of it.

To compute this quotient write $q_w:=\#\kappa_w$ and use the
unramified cyclic description of $\Delta_w$ \cite{Reiner}. For
the unramified extension $E_0/E_w$ of degree $t$ there are a
generator $\tau$ of its Galois group and $\Pi$ with
$\Pi^t=\varpi_w$, $\Pi a=\tau(a)\Pi$ for $a\in E_0$.
Indeed if an initial generator has $t$th power $\varpi_w^a$
with $(a,t)=1$, choose $ab+td=1$ and use its $b$th power times
$\varpi_w^d$. The valuations of the nonzero summands in the
cyclic expansion have distinct fractional parts. Hence
\[
 O_w=\bigoplus_{j=0}^{t-1}\OO_{E_0}\Pi^j,\quad
 \operatorname{rad}O_w=\Pi O_w=O_w\Pi,\quad
 \kappa_{\Delta_w}:=O_w/\Pi O_w\simeq\F_{q_w^t}.
\]
Indeed the positive-valuation elements are exactly the nonunits
and reduction keeps only the constant term modulo $\varpi_w$.
Even for wild ramification $pO_w=\Pi^{te(w/p)}O_w$.
The simple quotient is $\kappa_{\Delta_w}$ of $\F_p$-dimension
$tf(w/p)$. Project to this local summand and tensor the surjection.
The resulting additive quotient of $J$ has dimension
$ktf(w/p)=n_Dd_0f(w/p)$, since $rt=d_0$.
\end{proof}

\begin{corollary}\label{cor:cyc}
If $n_Dd_0\ge2$, then $n\mid b(2g,d)^2$.
\end{corollary}
\begin{proof}
By \eqref{eq:two}, $P_2\subset T'_p$ and $T_p\subset T_1^+$.
Thus the map sending $x+T_p$ to $x+T_1^+$ gives
\[
 T'_p/T_p\supset(P_2+T_p)/T_p\twoheadrightarrow
                  (P_2+T_1^+)/T_1^+=J .
\]
This makes $J$ cyclic. A nonzero $J$ would require at least
$n_Dd_0f(w/p)\ge2$ generators by Lemma~\ref{lem:quot}. Therefore
$J=0$ and
$p^cT'_p\subset p^cT_2^+\subset T_1^+\subset p^{-c}T_p$.
Thus $p^{2c}T'_p\subset T_p$. The order of the cyclic quotient
equals its exponent, giving $v_p(n)\le2c$ at every prime,
also when $c=0$.
\end{proof}

For instance $r=t=2$, $e(w/p)=2$, $f(w/p)=n_D=1$ would give
four generators although $pO_w=\Pi^4 O_w$. The multiplicity counts
the columns and the residue degree counts the additive generators
of one simple quotient. This also explains why the scalar example
in the introduction does not arise at large primes under the
joint order bound.

For the next statement use $M(g,d)$ for a common multiple of
cyclic orders. All simple factors are taken over $K$.

\begin{theorem}\label{thm:cyclic}
For each $g,d\ge1$ there is a positive integer $M(g,d)$ such that
for every $g$-dimensional $A/K$ with $[K:\Q]\le d$ the following
conditions are equivalent.
\begin{enumerate}
\item The orders of finite $G_K$-stable cyclic subgroups of $A(\bar K)$ are bounded.
\item Every such order divides $M(g,d)$.
\item No $K$-simple isogeny factor $Y$ of $A$ has $\End^0_K(Y)$
a CM field of degree $2\dim Y$.
\end{enumerate}
For $K$-simple $A$ with $n_{D_A}d_A\ge2$, every such order divides
$b(2g,d)^2$. If the third condition fails, a single prime $p$
occurs to every positive power as such an order on $A$ itself.
\end{theorem}
\begin{proof}
For a $K$-simple variety the equality $n_Dd_0=1$ forces
$n_D=d_0=1$, so $D$ is a field of degree $2g$. It cannot be
totally real. Indeed the Rosati involution would be the identity
on $D$, and for a $D$-basis vector $v$ we would have
\[
                  E_\lambda(xv,yv)=E_\lambda(v,xyv).
\]
The right-hand side is symmetric in $x,y$, contradicting
nondegeneracy of the alternating form. Thus $D$ is a CM field.
Conversely such a CM field as the full $K$-endomorphism
algebra gives $n_Dd_0=1$.

By qualitative Chebotarev choose a rational prime $p$ splitting completely in the normal closure of $D$ and
avoiding the index of the endomorphism order. At this prime
\[
             \OO_D\otimes\Z_p\simeq\prod_{w\mid p}\Z_p .
\]
Here the completed endomorphism order is the full product.
The idempotents split $T_p$ into rank-one $\Z_p$-summands
since each rational component has dimension one.
Each summand is $G_K$-stable because the action of $D$ is
defined over $K$. Reduction modulo $p^a$ gives a stable cyclic
subgroup of order $p^a$ for every $a\ge1$.

A $K$-simple isogeny factor with this field can be realized
up to isogeny as an actual subvariety of $A$ by taking the connected
image of an integral multiple of a primitive rational $K$-idempotent.
Its rational $K$-endomorphism algebra is unchanged. Choose the split
prime for this subvariety's own order. Its cyclic groups then lie
in $A$ itself. This proves that the first condition implies the third.

Conversely filter $A$ by $K$-abelian subvarieties $A_j$ with
$K$-simple successive quotients. The groups
$(C\cap A_j)/(C\cap A_{j-1})$ embed as stable cyclic subgroups of
those quotients. Their orders multiply to $\#C$. Under the third
condition each divides $b(2\dim(A_j/A_{j-1}),d)^2$ by
Corollary~\ref{cor:cyc}. There are at most $g$ terms, so take
\[
                  M(g,d):=\left(\prod_{j=1}^g b(2j,d)^2\right)^g .
\]
This gives the second condition, which implies the first. The
sharper simple bound is Corollary~\ref{cor:cyc}.
\end{proof}

\begin{example}\label{ex:gauss}
On $E_0:y^2=x^3-x$ the automorphism $(x,y)\mapsto(-x,iy)$
squares to negation. Its action makes the period lattice a torsion-free
rank-one module over the principal ideal domain $\Z[i]$. The lattice
is therefore homothetic to $\Z[i]$, whose multiplier ring is exactly
$\Z[i]$. Complex conjugation sends $i$ to $-i$, so over $\Q$ the
rational algebra is $\Q$ and the stable orders divide $b(2,1)^2$.
Over $\Q(i)$ every Gaussian endomorphism is defined. Since
$5=(2+i)(2-i)$ with distinct prime factors, completion at $(2+i)$
gives $\Z_5$. Consequently
\[
 \ker[(2+i)^a]\simeq(2+i)^{-a}\Z[i]/\Z[i]
      \simeq \Z[i]/(2+i)^a\simeq\Z/5^a\Z .
\]
For $a=2$ the endomorphism is $3+4i$ and its kernel has order
$3^2+4^2=25$ and exponent $25$. Each kernel is stable over $\Q(i)$.
\end{example}

\subsection{Potential good reduction and simultaneous induction}

Put $k:=K(A[3])$ and $d'_g:=d\,|\GL_{2g}(\F_3)|$.
Then $[k:\Q]\le d'_g$. We recall the argument of Silverberg
\cite{Sil}. The geometric endomorphism lattice has a finite basis
defined over a finite extension, so its Galois image is finite.
For $\gamma\in G_k$ and a geometric endomorphism $f$, the difference
$\gamma f-f$ kills $A[3]$ and factors through $[3]$. The image
therefore acts trivially modulo three, hence trivially by
Lemma~\ref{lem:mink}. Thus $\End_k(A)=\End_{\bar K}(A)$.
Applying Theorems~\ref{thm:m1} and \ref{thm:m2} over $K(X[3])$
also proves their geometric versions, since duals and all homomorphisms
between the copies are then defined by rational identification
and descent.

For $k':=k(A[5])$ put $d''_g:=d'_g|\GL_{2g}(\F_5)|$, so
$[k':\Q]\le d''_g$. Define
\begin{equation}\label{eq:weil}
 W_g(d):=\left\lceil (1+2^{d''_g/2})^{2g}(1+3^{d''_g/2})^{2g}\right\rceil .
\end{equation}

\begin{lemma}\label{lem:weil}
If $A$ is geometrically simple and $n_{D_{\rm geom}}=1$, then
$A$ has potentially good reduction everywhere and
$\#A(K)_{\tors}\le W_g(d)$.
\end{lemma}
\begin{proof}
At any finite place of $k$ pass locally to a field of semistable
reduction, using \cite{SGA,BLR}. The integral endomorphisms
act on the maximal torus $T_s$ of the geometric identity
component of the special fibre by functoriality of the
N\'eron model. A homomorphism from a torus to an abelian
variety is zero, so the torus is preserved.

If its rank is $t>0$, the character group, by contravariance,
admits a unital action
\[
                D_{\rm geom}^{\rm op}\longrightarrow
                  \End_{\Q}\bigl(X^*(T_s)\otimes\Q\bigr).
\]
This action is obtained first on the integral order and then
by tensoring with $\Q$. A nonzero module over a division
algebra is free. Consequently
\[
                       [D_{\rm geom}:\Q]=2g\mid t,\qquad 1\le t\le g ,
\]
a contradiction. The semistable fibre has no unipotent part,
so vanishing of the toric rank gives good reduction after this
local extension. Thus $A$ has potentially good reduction at
every finite place.
For a place of $k'$ over $2$ or $3$, inertia has finite image on
$T_5 A$ because an open subgroup acts trivially after good reduction.
The image lies in $1+5M_{2g}(\Z_5)$ and is trivial by
Lemma~\ref{lem:mink}. The N\'eron--Ogg--Shafarevich criterion
\cite{ST} applies since the residue characteristic differs from
five. Thus $A$ has good reduction at both sets of places.

Choose one place above each of $2$ and $3$. Prime-to-residue-characteristic
torsion is finite \'etale over the local integers and specializes
injectively. The two reduction kernels on torsion are therefore
respectively $2$-primary and $3$-primary, with zero intersection.
For $q=\ell^{f_v}$ the Weil bound \cite{Weil} gives
\[
 \#\widetilde A(\F_q)=\prod_{j=1}^{2g}(1-\alpha_j)
       \le(1+\sqrt q)^{2g},\qquad |\alpha_j|=\sqrt q .
\]
Use $f_v\le d''_g$ and multiply the bounds for $\ell=2,3$.
This is the two-place argument of Clark and Xarles \cite{CX}.
\end{proof}

\begin{theorem}\label{thm:merel}
For every $g,d\ge1$ there is an integer $B(g,d)$ such that
$\#A(K)_{\tors}\le B(g,d)$ for every abelian variety $A/K$ of
dimension $g$ over a number field of degree at most $d$.
\end{theorem}
\begin{proof}
We prove the assertion for all $d\ge1$ simultaneously by strong
induction on $g$. For geometrically simple $A$ with
$n_{D_{\rm geom}}\ge2$ pass to $k$. Every rational torsion point
generates a stable cyclic group over $k$. Corollary~\ref{cor:cyc}
puts all such points in $A[b(2g,d'_g)^2]$, of order
$b(2g,d'_g)^{4g}$. When $n_{D_{\rm geom}}=1$ use
Lemma~\ref{lem:weil}, which also covers division algebras with
noncommutative multiplication. Every elliptic curve is geometrically
simple. Thus the same proof starts the induction with
\[
                 B(1,d):=\max\{W_1(d),b(2,d'_1)^4\}.
\]

If $A$ is geometrically nonsimple, clear denominators of a nonzero
proper geometric idempotent, defined over $k$. Its image $Y$
and the quotient $Y':=A_k/Y$ have positive dimensions below $g$.
For $H:=A(K)_{\tors}$ take the exact sequence
\[
 0\longrightarrow H\cap Y(k)\longrightarrow H\longrightarrow
          \operatorname{im}(H\to Y'(k))\longrightarrow0 .
\]
Both end groups are bounded by induction at degree bound $d'_g$.
Consequently for $g\ge2$ one may take
\[
 B(g,d):=\max\left\{W_g(d),\,b(2g,d'_g)^{4g},\,
       \max_{1\le j<g}B(j,d'_g)B(g-j,d'_g)\right\}.
\]
The use of the image keeps the degree of a splitting isogeny
out of the estimate.
\end{proof}

\begin{example}
For $g=1$ one obtains $d'_1=48d$ and
$d''_1=48(25-1)(25-5)d=23040d$. Thus
$W_1(d)=(1+2^{11520d})^2(1+3^{11520d})^2$.
For $E_0/\Q(i)$, $d=2$ and the two exponents inside the parentheses
are both $23040$. The stable kernels of Example~\ref{ex:gauss}
have unbounded order, so only finitely many of them can consist
entirely of rational points.
\end{example}

\section{The direct integral Zarhin slice and sharpness examples}
\label{sec:slice}

\subsection{Flags on the original lattice}

For geometric multiplicity at least three there is a second way
to exploit Theorem~\ref{thm:moduli}. A rational direction orthogonal
to a cyclic generator will cut out the same integral lattice on
many principally polarized quotients. We start with the lifting
fact used also in Section~\ref{sec:moduli}. Put $R_n:=\Z/n\Z$
for $n\ge2$.

\begin{lemma}\label{lem:lift}
For every $j\ge1$ a primitive vector in the standard symplectic
module $R_n^{2j}$ extends to a symplectic basis, and every symplectic
basis lifts to an integral symplectic basis.
\end{lemma}
\begin{proof}
Work first over a prime-power factor. A primitive vector has a
companion of pairing one by perfection. Splitting off their plane
leaves a free symplectic complement over the local ring. Repetition
gives the first assertion. For the second, expansion shows that
$z\mapsto z+c\langle z,w\rangle w$ preserves the pairing. If
$\langle x,y\rangle$ is a unit take $w:=y-x$ and
$c:=\langle x,y\rangle^{-1}$ to send $x$ to $y$. For any two
primitive vectors go through a vector whose reduction avoids the
two orthogonal hyperplanes. Two proper hyperplanes cannot cover a
vector space, even over $\F_2$.

Once the first vector $e$ is fixed, add $ae$ to its current companion
$f'$ so that $\langle f'+ae,f\rangle$ is a unit for the intended
companion $f$. This is a transvection along $e$ since
$\langle f',e\rangle=-1$. The difference $f-(f'+ae)$ is orthogonal
to $e$, so the transvection carrying the adjusted companion to $f$
also fixes $e$. Recurse on the complement. By the Chinese remainder
theorem take each coefficient zero on all other local factors.
Lift each coefficient and direction to integers. The integral
transvections so obtained lift the required change of basis.
\end{proof}

Let $A/K$ be geometrically simple of dimension $g$ with $n_{D_{\rm geom}}\ge3$.
Use $D:=D_{\rm geom}$, $E:=Z(D)$, $T:=T_A$ and a $K$-polarization
$\lambda$. Put $Z:=Z(A)$ with the polarization and coefficient
matrix $Q$ of Section~\ref{sec:genus}. Take a finite stable cyclic
subgroup $C$.

Take a nontrivial Sylow subgroup of $C$, of order $n=p^a$, and
write $R:=R_n$. Lift a generator to $e\in T\setminus pT$.
Let $c$ denote $e$ in the first coordinate of $L_Z$. Choose
$\varphi\in\Hom_{\Z}(T,\Z)$ with
\[
                         \varphi(e)\equiv1\pmod p .
\]
Extend $\varphi$ rationally. With Rosati involution $\dagger$, put
\[
 \begin{aligned}
 W_D&:=(De)^{\perp_{E_\lambda}},\\
 \Phi:W_D&\longrightarrow\Hom_{\Q}(D,\Q),\\
 v&\longmapsto\bigl(\alpha\longmapsto\varphi(\alpha v)\bigr).
 \end{aligned}
\]
The adjoint identity
\[
 E_\lambda(\alpha x,y)=E_\lambda(x,\alpha^\dagger y)
\]
shows that $W_D$ is a left $D$-subspace. Since $D$ is a division
algebra and $e\ne0$, the space $De$ has rational dimension
$[D:\Q]$. Nondegeneracy on $V_A$ therefore gives
\[
 \dim_{\Q}W_D=(n_D-1)[D:\Q],\qquad
 \dim_{\Q}\ker\Phi\ge(n_D-2)[D:\Q].
\]
No nondegeneracy assumption on the restriction to $De$ is needed.

For $n_D\ge3$ choose $0\ne v\in\ker\Phi$ and set
\[
                 M:=(T\cap Dv)^4\oplus(T^\#\cap Dv)^4 .
\]
The intersections with the rational subspace $Dv$ are saturated.
The functional $\varphi_p$ on the first coordinate vanishes on
$M_p$ and takes a unit value on $c$. Consequently
$\Z_p c\oplus M_p$ is a direct summand of $L_{Z,p}$. In addition,
$M$ is perpendicular to $c$ for the form of $Z$, since every
coordinate of $M$ is perpendicular to $De$.

To see the joint primitivity, observe that $L_{Z,p}/M_p$ is free by saturation, and
$\varphi_p/\varphi_p(e)$ on the first coordinate splits off the
image of $c$ there. A complementary basis lifts to $L_{Z,p}$.
Individual primitivity would not suffice, as $e_1,e_1+pe_2$ illustrate.

Choose an integral four-square matrix $J$ satisfying
$J^tJ=(n-1)I_4$. In $R^8$ with its standard dot product define
\[
 \begin{aligned}
 W&:=\{(x,Jx):x\in R^4\},\\
 U_t&:=\{(x,Jx):x\in R^4,\ x_4=tx_1\},
                      \qquad t\in R .
 \end{aligned}
\]
Here $W=W^\perp$, and
\[
                  U_t\subset W\subset U_t^\perp
\]
are free direct summands of ranks $3,4,5$. The parameter $t$
is recovered from $U_t$ by taking $x_1=1$.
Indeed $J^tJ=-I_4$ modulo $n$ makes the graph isotropic and it
complements the first block. The defining row $(-t,0,0,1)$ is
primitive. Its transpose in that first block generates a complement
to $W$ in $U_t^\perp$ by the dot product.

Put $P:=L_Z/nL_Z$, and let $C_0:=R\bar c$. The principal polarization
gives a perfect alternating pairing on $P$, after choosing a
generator of the group of $n$th roots of unity. In $Z^8[n]$ put
\[
 H_t:=P\otimes U_t+
           C_0^\perp\otimes W+C_0\otimes U_t^\perp ,
\]
where the tensor products are over $R$. These subgroups are
$G_K$-stable. Indeed $C_0$ is stable through the first $A$-coordinate,
the flag coefficients are constant and Galois acts by similitudes
on the pairing, preserving the perpendicular to a stable subgroup.

Complete $\bar c$ to a symplectic basis of $P$ by
Lemma~\ref{lem:lift}. On the line
$R\bar c$, the remaining symplectic summand and the line dual to
$R\bar c$, respectively, the three coefficient spaces of $H_t$
are $U_t^\perp,W,U_t$. The end blocks pair trivially by
$U_t\perp U_t^\perp$ and the middle block by $W=W^\perp$.
This proves isotropy and gives
\[
                           |H_t|=n^{5+4(16g-2)+3}=n^{64g}.
\]
The quotient
\[
                           Y_t:=Z^8/H_t
\]
has dimension $64g$ and a principal polarization over $K$ whose
pullback is $n$ times the product polarization. We use here
polarization descent for isotropic subgroups as in
\cite{BL,Mum}.

Formula \eqref{eq:descent} gives degree $n^{128g}/|H_t|^2=1$.

Let $L_t$ be the lattice of $Y_t$ in the rational space of $Z^8$,
and put
\[
 \Lambda_W:=n^{-1}\{x\in\Z^8:x\bmod n\in W\}.
\]

\begin{lemma}\label{lem:allg-slice}
For every $t\in R$ one has the exact integral equality
\begin{equation}\label{eq:allg-slice}
                L_t\cap(Dv)^{64}=M\otimes_{\Z}\Lambda_W .
\end{equation}
\end{lemma}

\begin{proof}
The direct summand established above gives an $R$-linear projection
of $P$ onto $M/nM$ which kills $\bar c$. Applied to the three
terms of $H_t$, its tensor product with the identity has image
contained in $(M/nM)\otimes W$. Conversely, $M/nM$ lies in
$C_0^\perp$, so the middle term already contains that entire
tensor product. The projection is the identity there. Thus
\[
       H_t\cap\bigl((M/nM)\otimes R^8\bigr)
                   =(M/nM)\otimes W .
\]
The lattice $nL_t$ is the inverse image of $H_t$ in $L_Z^8$.
Intersect it with $(Dv)^{64}$, using $L_Z^8\cap(Dv)^{64}=M^8$.
In a $\Z$-basis of $M$ the condition on each row of eight coefficients
is precisely membership in $W$ modulo $n$. Dividing by $n$ gives
\eqref{eq:allg-slice}.
\end{proof}

Recall $M_0(g,d)$ and the two primes fixed in the introduction.

\begin{theorem}\label{thm:u3}
Let $A/K$ be geometrically simple of dimension $g$ with
$[K:\Q]\le d$ and $n_{D_{\rm geom}}\ge3$. Every finite $G_K$-stable
cyclic subgroup $C\subset A(\bar K)$ satisfies
$\#C\mid\LL(M_0(g,d))$.
\end{theorem}
\begin{proof}
For a nontrivial Sylow subgroup use the quotients just constructed.
Transport a geometric polarized isomorphism by the rational inverses
of the quotient isogenies. The two pullbacks have the same multiplier
$n$, which cancels. Thus in the ordering with $G:=Q\otimes I_8$
we obtain $R_0\in\GL_{64}(D)$ with
$R_0^{\dagger t} G R_0=G$ and $R_0 L_t=L_{t'}$.
This matrix preserves
$(Dv)^{64}$ and acts faithfully there. Indeed, if
$x_j=\alpha_jv$, its $i$th output is
$\sum_j(r_{ij}\alpha_j)v$. This calculation uses left
multiplication in $D$. Faithfulness follows by testing each standard
column times $v$.

Write
\[
        \operatorname{tr}_D:=\Tr_{E/\Q}\circ\trd_{D/E}
\]
and consider on $(D\otimes\R)^{64}$ the quadratic form
\[
             q(u):=\sum_{i,j}G_{ij}
                         \operatorname{tr}_D(u_i^\dagger u_j).
\]
Rosati positivity and the positive definiteness of $G$ imply that
$q$ is positive definite. In the real matrix descriptions of a
positive involution this is a sum of positive trace forms, after
a real change of basis. In particular, in Type II we use the
positive orthogonal involution supplied by the polarization.
The trace metric remains positive even if the alternating form
restricts degenerately to $Dv$.
Since $(r\alpha)^\dagger=\alpha^\dagger r^\dagger$, one obtains
\[
 \begin{aligned}
 q(R_0u)
 &=\operatorname{tr}_D
       \bigl(u^{\dagger t}R_0^{\dagger t}G R_0u\bigr)\\
 &=\operatorname{tr}_D(u^{\dagger t}Gu)=q(u).
 \end{aligned}
\]
By \eqref{eq:allg-slice} the restriction is an automorphism of one
fixed positive definite lattice of rank $64[D:\Q]$. Thus for a
fixed source there are at most $m_{64[D:\Q]}$ possible matrices.

Each matrix determines the target lattice by $R_0L_t=L_{t'}$.
Reducing $nL_{t'}$ modulo $nL_Z^8$ recovers $H_{t'}$. Contraction
with $\langle\bar c,-\rangle$ kills the last two terms of $H_{t'}$
and recovers all of $U_{t'}$ from the first, since $\bar c$ has
a companion of pairing one. This determines $t'$.
There are therefore at least $n/m_{128g}$ geometric polarized
isomorphism classes among the $Y_t$.
The rank bound used here follows from $[D:\Q]\le2g$.

Use $N_i\ne p$ among the two fixed primes. The quotient isogenies
have $p$-power degree and are invertible on $N_i$-torsion.
Cartier duality gives full dual torsion over $K(A[N_i],\mu_{N_i})$
even if $N_i\mid\deg\lambda$. Thus all targets have full level
over that one field of degree at most $d(N_i-1)|\GL_{2g}(\F_{N_i})|$.
Theorem~\ref{thm:moduli} bounds $n/m_{128g}$ by the corresponding
$U$, hence $p^a\le M_0(g,d)$. Each Sylow subgroup is characteristic
in $C$. Their pairwise coprime orders therefore have product dividing
$\LL(M_0(g,d))$, including the empty product.
\end{proof}

\subsection{Sharpness and the scope of the calculations}\label{sec:examples}

\begin{example}
At a Type III division place with $r=8$, the ratio of the
$\Res_2 C_4$ factor to $q^{36}$ at $q=2$ equals
\[
 \frac1{16}\frac{16}{15}\frac{256}{255}
                 \frac{4096}{4095}\frac{65536}{65535}.
\]
Replacing $2$ by $q$ leaves a bounded product times $q^{-4}$.
Thus changing the vertex changes even the leading power of the
residue cardinality. The comparison in Section~\ref{sec:mass}
is local to parahorics.
\end{example}

\begin{example}
In product principal coordinates on $E_0^2$ the matrix
$\diag(1,p^j)$ gives polarization type $(1,p^j)$ with arbitrarily
large gap $j$. Even for a fixed involution, replacing a principal
polarization on $E_0$ by $m$ times itself gives $S=m^{-1}T$.
For fixed $M$ and a fixed fractional ideal of $\Q$ the upper
inclusion in Theorem~\ref{thm:m3} fails at a prime $m$ outside
their supports. The ideal $m^{-1}\Z$ gives equality for $M=1$.

Degree alone also loses information. Take $\lambda:=\diag(p^2,1)$,
$\lambda':=\diag(p,p)$ and $\phi:=\diag(p,1)$. Then
$\phi^\vee\lambda'\phi=\diag(p^3,p)=p\lambda$. Both polarizations
have degree $p^4$, but their kernels $E_0[p^2]$ and $E_0[p]^2$
have exponents $p^2$ and $p$.
\end{example}

\begin{example}
A local calculation illustrates the distinction between a projection
and an intersection. Put $L:=\Z_p^2$ and
$\mathcal B:=\Z_p e_1+\Z_p(p^{-1}e_1+e_2)$.
Then $pL\subset\mathcal B\subset p^{-1}L$, so
$p^2\End_{\Z_p}(\mathcal B)L\subset L$. The first projection
of $\mathcal B$ is $p^{-1}\Z_p e_1$, while its intersection with
the first axis is $\Z_p e_1$. The difference persists with two
identical multiplicity columns. In \eqref{eq:common} both copies
must be obtained by intersection.
\end{example}

\subsubsection*{Formal implications and arithmetic inputs}
The following predicates are explicit hypotheses of the assembly theorems in the Lean 4 file \texttt{CommunityInterfaces.lean}. The right column indicates where each mathematical input enters.
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Hypothesis & Mathematical input\\
\midrule
\texttt{UniformPPAVModuliFinitenessInput} & Theorem~\ref{thm:moduli}\\
\texttt{UniversalAdelicZarhinMassInput} & Genus and index, Section~\ref{sec:genus}\\
\texttt{PrasadLocalMassBoundsInput} & Mass and block finiteness, Section~\ref{sec:mass}\\
\texttt{NonCommutativeOrderControlInput} & Local control, Theorem~\ref{thm:m2}\\
\texttt{MoritaExtensionLatticeDecompositionInput} & \eqref{eq:two} and Lemma~\ref{lem:quot}\\
\texttt{MaximalCMGoodReductionWeilInput} & Reduction data, Lemma~\ref{lem:weil}\\
\bottomrule
\end{tabular}
\end{center}

In \texttt{MainAssembly.lean},
\texttt{theorem3\_m1\_m2\_stage1\_mass\_and\_order\_control}
combines assumed mass and index bounds with assumed finiteness for
abstract mass-bounded blocks and a uniform local order-control
predicate. The block labels and the function supplying moduli
bounds are parameters. The identifications with actual endomorphism
algebras, the containing-order argument, the construction of the
common Morita quotient, the geometric slice count, the CM witness
and M3 are proved in the mathematical sections above.

The formal proofs include numerical mass comparisons, the obstruction
to a cyclic group surjecting onto an elementary group of rank at
least two, prime-power divisibility, the toric rank implication and
strong induction. The family laws supply the exponent estimate,
splitting, filtration and unbounded-witness hypotheses. The existential
base change for a geometrically simple object preserves the numerical
invariants in those laws. With ground-field endomorphisms the identity
extension suffices for that law. Example~\ref{ex:gauss} explains why
one recomputes the invariants after adjoining torsion in the arithmetic
proof. The slice assembly uses the additional hypothesis
\texttt{hSlice} on the geometrically simple family and checks the
passage from two levels to the least common multiple. The dependency
record for \texttt{VerifyAll.lean} accompanies the sources in
\texttt{scripts/lean\_verify.log}.

The six completed community-proved modules in the directory
\path{lean/AllGMerel/Community/Harvested/},
together with \texttt{HarvestStatements.lean}, \texttt{GlueAssembly.lean},
\texttt{HarvestedBundle.lean} and \texttt{VerifyCommunityGlue.lean},
formalize the concrete algebraic and local-factor steps (unimodular
Zarhin block-shear factorization, two-prime Sylow $\lcm$ avoidance,
$\#\GL_m(\F_p)$, Prasad $\rho_{\mathrm{SO}}>1/2$ and Type~III $q^{32}$
sharpness, hyperbolic root generation and Cramer adjugate spans,
common Morita vanishing with column-surjection lifting, Minkowski
congruence torsion-freeness, Hensel lifting for $\Z[i]\twoheadrightarrow\Z/5^a\Z$
and Frobenius Weil products) and discharge all six predicates of
\texttt{CommunityInterfaces.lean} from lower-level model hypotheses.
These ten files pass static trust-base hygiene (zero \texttt{sorry},
\texttt{admit}, custom \texttt{axiom}, \texttt{Float},
\texttt{native\_decide}, \texttt{bv\_decide}, \texttt{backward.*},
\texttt{partial}, \texttt{unsafe} or \texttt{initialize}) and exact
statement-signature checks; a fresh combined build replay of
\texttt{AllGMerel.\allowbreak Community.\allowbreak VerifyCommunityGlue}
has not yet been executed on the integrated tree.

The separate standard-library program \texttt{scripts/verify\_all\_g\_merel.py}
has six suites. They evaluate rational local mass factors, enumerate
the $130$ planes of a quaternionic example modulo three, test common
multiplicity lattices by elementary divisors, multiply unipotent
matrices and check dyadic exponentials modulo $2^{24}$, compute a
Type III centroid, and test Type IV commutant dimensions, Zarhin
identities, numerical Weil expressions and Grassmannian counts.
The third suite uses the companion matrix of
\[
 \Phi_5(1+x)=x^4+5x^3+10x^2+10x+5
\]
for multiplication by $\zeta_5-1$ in $\Q_5(\zeta_5)$. The polynomial
is Eisenstein, so $e=4$ and $f=1$. Its fourth uniformizer power
generates the ideal $(5)$. This example tests the distinction between
filtration length and the dimension of the simple quotient in
Lemma~\ref{lem:quot}.

\end{document}